\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp Stability at Degenerate Equality Cases},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2, December 22, 2026}
}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Kn}{\mathcal{K}_n}
\newcommand{\Kt}{\mathcal{K}_3}
\newcommand{\Z}{\mathcal{Z}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\relint}{\operatorname{relint}}
\newcommand{\proj}{\operatorname{proj}}
\newcommand{\vol}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\defeq}{\coloneqq}
\newcommand{\eps}{\varepsilon}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\JBM}{J_{\mathrm{BM}}}
\newcommand{\JRS}{J_{\mathrm{RS}}}
\newcommand{\JLW}{J_{\mathrm{LW}}}
\newcommand{\ERS}{E_{\mathrm{RS}}}
\newcommand{\ELW}{E_{\mathrm{LW}}}
\newcommand{\ZBM}{\mathcal{Z}_{\mathrm{BM}}}
\newcommand{\ZRS}{\mathcal{Z}_{\mathrm{RS}}}
\newcommand{\ZLW}{\mathcal{Z}_{\mathrm{LW}}}
\newcommand{\sgn}{\operatorname{sgn}}

\title{\bfseries Sharp Stability at Degenerate Equality Cases}
\author{Dakota Charles Baker\\
  \href{mailto:dcb@dakotacharlesbaker.com}{\texttt{dcb@dakotacharlesbaker.com}}}
\date{Version 2, December 22, 2026}

\begin{document}

\maketitle

\begin{abstract}
Several classical inequalities of convex geometry are equalities not only at
their familiar extremizers but also at degenerate configurations: a pair of
compact convex sets whose Minkowski sum lies in a hyperplane, a convex set of
dimension less than $n$, a convex set with a planar projection of zero area.
Stability theorems near the familiar extremizers have constants that depend
on the inradius, or measure distance relative to the volume or up to affine
maps, and give no information in the Hausdorff metric at the degenerate configurations.  We normalize compact convex sets by the sum of their
coordinate widths, which keeps every lower-dimensional set other than a point,
measure the Hausdorff distance modulo translations to the whole equality set,
and determine the sharp local stability exponent at every equality
configuration of three inequalities.  For the Brunn--Minkowski inequality in
$\R^n$, at an equality pair whose Minkowski sum has dimension $m=n-r$, the
exponent is $n/r$ for pairs that are not translates, $n/(n^2+r)$ for
translates with $m\geq2$, and $n/(n^2+r-1)$ for translates with $m=1$.  At
$r=0$ this is Diskant's exponent $1/n$, which cannot be improved.  On the
smaller class of axis-parallel boxes the exponents are $n/r$, $n/(2n+r)$ and
$n/(2n+r-1)$.  For the Rogers--Shephard inequality the exponent is $1$ at a
simplex, $1/(r+1)$ at an $(n-r)$-dimensional convex hull of at most $n+1$
points, and $1/r$ at every other $(n-r)$-dimensional convex set.  For the
Loomis--Whitney inequality in $\R^3$ the six types of equality configuration
have exponents $1/3$, $1/4$, $1/2$, $1$, $1/5$ and $1/3$, and the distance to
the equality set is at most $50$ times the fifth root of the deficit.  Every
exponent is attained.
\end{abstract}

\noindent\emph{Note on this version.} Version~2 writes out in full the proof
of the planar mixed-area formula used in \Cref{thm:angular}, the transport
property of the Knothe map, several short steps, and the standard facts used
in the proofs.  It gives a second source for the stability estimate near the
simplex used in \Cref{prop:RS-estimates}, adds locators to the citations, and
states two remarks on the literature more precisely.  No result changed; the
last sentence of \Cref{lem:widths} now names the four parts that hold in any
Euclidean space.

\section{Introduction}
\label{sec:introduction}

For compact convex sets $K,L\subset\R^n$ the Brunn--Minkowski inequality
\[
  \Bigl\lvert\tfrac12(K+L)\Bigr\rvert^{1/n}
  \;\geq\;\tfrac12\bigl(\vol{K}^{1/n}+\vol{L}^{1/n}\bigr)
\]
is an equality when $K$ and $L$ are homothetic, and also when $K+L$ lies in a
hyperplane.  Quantitative forms of the inequality bound the distance from a
near-equality pair to the homothetic pairs by a power of the deficit.  In the
Hausdorff metric, Diskant proved that for convex bodies whose inradii are at
least $\rho>0$ and whose circumradii are at most $R$, the Hausdorff distance
after a translation and a rescaling to equal volume is at most
$C(n,\rho,R)$ times the $n$-th root of the deficit~\cite{Diskant73}; see
\cite[(3.2)]{BoroczkyMachadoRamos} for this formulation, and
Groemer~\cite{Groemer88} for related Hausdorff estimates.
In the volume metric the sharp exponent for convex bodies is
$1/2$~\cite[Theorem~1 and p.~2512]{FigalliMaggiPratelli} (see also
\cite[Theorem~1.5]{FigallivanHintumTiba23});
for arbitrary measurable sets quantitative stability was proved by Figalli
and Jerison~\cite[Theorem~1.3]{FigalliJerison} and, with the sharp exponent $1/2$, by
Figalli, van Hintum and Tiba~\cite[Theorems~1.3 and~1.5]{FigallivanHintumTiba23},
who also treat the Pr\'ekopa--Leindler and Borell--Brascamp--Lieb
inequalities~\cite[Theorem~1.6 and Corollary~1.7]{FigallivanHintumTiba25}.
For the Hausdorff distance from Minkowski averages to their convex hulls, see
\cite[Theorem~1.4]{vanHintum26}.
In all of these the sets have positive volume, and in the Hausdorff results
the constants degenerate as the inradius tends to zero.

The Rogers--Shephard inequality $\vol{K-K}\leq\binom{2n}{n}\vol{K}$ is an
equality, among convex bodies, exactly for simplices~\cite{RogersShephard}.
B\"or\"oczky proved that its deficit controls the Banach--Mazur distance to a
simplex linearly~\cite[Theorem~1]{Boroczky}; see
\cite[Theorem~1.5]{BrandenbergGonzalezMerinoGrundbacher} for linear-order
estimates near the simplex for Rogers--Shephard-type inequalities.
The Loomis--Whitney inequality in $\R^3$,
\[
  \vol{K}^2\;\leq\;\vol{\pi_{12}K}\,\vol{\pi_{13}K}\,\vol{\pi_{23}K},
\]
where $\pi_{ij}$ is the orthogonal projection onto the coordinate plane of
$x_i,x_j$~\cite{LoomisWhitney}, is an equality for boxes with edges parallel
to the coordinate axes.  Ellis, Friedgut, Kindler and Yehudayoff proved that
its relative deficit controls the relative symmetric difference from a box
linearly~\cite[Corollary~2]{EFKY}.
For functions, stability of near-extremisers of the Loomis--Whitney inequality
and its adjoint, in the framework of Finner's inequality, is studied
in~\cite[Theorems~1.1 and~1.4]{BennettOh}.
Both inequalities are also equalities on degenerate sets: both sides of the
Rogers--Shephard inequality vanish when $\dim K<n$, and both sides of the
Loomis--Whitney inequality vanish when a coordinate projection of $K$ has zero
area.

These degenerate equality configurations are limits of nondegenerate ones,
and the stability theorems above give no information in the Hausdorff
metric as they are approached.  In this paper we determine the sharp local stability exponent at
\emph{every} equality configuration, degenerate or not, of the
Brunn--Minkowski, Rogers--Shephard and Loomis--Whitney inequalities.

\subsection{Setting}
\label{subsec:setting}

For a nonempty compact convex set $K\subset\R^n$ let
$h_K(u)=\max_{x\in K}\langle u,x\rangle$ be its support function and
$w_K(u)=h_K(u)+h_K(-u)$ its width function, and put
\[
  W(K)=\sum_{i=1}^n w_K(e_i),
\]
the sum of the widths of $K$ in the coordinate directions.  Let $\Kn$ be the
set of nonempty compact convex sets $K\subset\R^n$ with $W(K)=1$.  It
contains every compact convex set of positive dimension, after a rescaling,
and no point.  On $\Kn$ we use the Hausdorff distance modulo translations,
\[
  d(K,L)=\inf_{z\in\R^n}\dH(K,L+z),
\]
and on pairs the distance
$d\bigl((K,L),(K',L')\bigr)=\max\{d(K,K'),d(L,L')\}$.  All the deficits below
are invariant under translations, and we regard $d$ as a metric on
translation classes.  We write $\vol{\cdot}$ for Lebesgue measure in the
dimension of the ambient space.

Each problem below has a continuous deficit $J\geq0$ on a metric space $X$
whose zero set $\Z$ is the set of equality configurations, and we write
$E(x)=\inf_{z\in\Z}d(x,z)$ for the distance to the whole equality set.

\begin{definition}[Local exponent]
\label{def:local-exponent}
For $z\in\Z$, the \emph{local exponent} of $J$ at $z$ is
\[
  \theta(z)=\sup\bigl\{\theta\geq0:\ \text{there are }C,\rho>0
  \text{ with }E(x)\leq C\,J(x)^{\theta}\text{ whenever }d(x,z)<\rho\bigr\}.
\]
We say that the local exponent is \emph{attained} when the estimate holds with
$\theta=\theta(z)$.
\end{definition}

Since $J$ is continuous and vanishes at $z$, an estimate with exponent
$\theta$ near $z$ implies one with every smaller exponent.  A local exponent
$\theta(z)$ that is attained is therefore described by two facts: the
estimate $E\leq CJ^{\theta(z)}$ holds near $z$, and for every
$\theta>\theta(z)$ the estimate $E\leq CJ^{\theta}$ fails in every
neighbourhood of $z$, whatever the constant.

\subsection{Main results}
\label{subsec:main-results}

\paragraph{Brunn--Minkowski.}
For $K,L\in\Kn$ put $M=\frac12(K+L)$ and
\[
\begin{gathered}
  \JBM(K,L)=\vol{M}^{1/n}-\tfrac12\bigl(\vol{K}^{1/n}+\vol{L}^{1/n}\bigr),\\
  \ZBM=\{(K,L):K=L+z\text{ for some }z\}\cup\{(K,L):\dim(K+L)<n\}.
\end{gathered}
\]
For a compact convex set $C\subset\R^n$ let
$w_1(C)\geq w_2(C)\geq\cdots\geq w_n(C)$ be its principal widths
(\Cref{def:principal-widths}); $w_1(C)$ is the diameter, $w_n(C)$ is the
minimum width, and exactly $\dim C$ of them are positive.

\begin{theorem}[Brunn--Minkowski at every equality pair]
\label{thm:BM}
Let $n\geq2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\JBM(K,L)=0$ for $K,L\in\Kn$ if and only if $(K,L)\in\ZBM$.
\item Let $(K_0,L_0)\in\ZBM$, $m=\dim(K_0+L_0)$ and $r=n-m$.  The local
exponent of $\JBM$ at $(K_0,L_0)$ is
\[
\begin{array}{l|c}
\text{equality pair}&\theta\\\hline
K_0\neq L_0\text{ modulo translation}&n/r\\[1mm]
K_0=L_0\text{ modulo translation},\ m\geq2&n/(n^2+r)\\[1mm]
K_0=L_0\text{ modulo translation},\ m=1&n/(n^2+r-1),
\end{array}
\]
and it is attained.  In the first line $r\geq1$ and $m\geq2$.  The same
table holds when $\Kn$ and the equality comparators are restricted to
polytopes, with no bound on their numbers of faces.
\item There are constants $C_n,c_n>0$ depending only on $n$ such that every
pair $(K,L)\in\Kn\times\Kn$ with $\dim M=n$ satisfies, with $q=d(K,L)$,
$b=w_2(M)$ and $\delta=\JBM(K,L)/\vol{M}^{1/n}$,
\[
  q^n\leq C_n\,b\,\delta,
  \qquad
  \JBM(K,L)\geq c_n\,\frac{q^n}{b}\Bigl(\prod_{i=1}^n w_i(M)\Bigr)^{1/n}.
\]
The factor $b$ in the first estimate is necessary in order
(\Cref{prop:b-necessary}).
\end{enumerate}
\end{theorem}

\paragraph{Boxes.}
Let $\Sigma=\{a\in[0,1]^n:\sum_ia_i=1\}$ and $B(a)=\prod_i[0,a_i]$, so that
$W(B(a))=1$.  The Brunn--Minkowski deficit of the pair $(B(a),B(b))$ is
\[
  J(a,b)=\Bigl(\prod_{i=1}^n\frac{a_i+b_i}{2}\Bigr)^{1/n}
  -\frac12\Bigl(\bigl(\textstyle\prod_ia_i\bigr)^{1/n}
     +\bigl(\textstyle\prod_ib_i\bigr)^{1/n}\Bigr).
\]
On $\Sigma\times\Sigma$ we use the distance
$\max\{\norm{a-a'}_\infty,\norm{b-b'}_\infty\}$.

\begin{theorem}[Brunn--Minkowski on boxes]
\label{thm:boxes}
Let $n\geq2$.  The zero set of $J$ on $\Sigma\times\Sigma$ is
\[
  \Z=\{a=b\}\cup\bigcup_{i=1}^n\{a_i=b_i=0\}.
\]
Let $(a^0,b^0)\in\Z$ and $r=\#\{i:a^0_i=b^0_i=0\}$.  The local exponent of
$J$ at $(a^0,b^0)$ is
\[
\begin{array}{l|c}
\text{equality pair}&\theta\\\hline
a^0\neq b^0&n/r\\[1mm]
a^0=b^0,\ n-r\geq2&n/(2n+r)\\[1mm]
a^0=b^0,\ n-r=1&n/(2n+r-1),
\end{array}
\]
and it is attained.  In the first line $r\geq1$ and $n-r\geq2$.
\end{theorem}

\paragraph{Rogers--Shephard.}
For $K\in\Kn$ put $\JRS(K)=\binom{2n}{n}\vol{K}-\vol{K-K}$, and let
\[
\begin{gathered}
  \F_n=\{K\in\Kn:\dim K<n\},
  \qquad
  \ZRS=\F_n\cup\T_n,\\
  \T_n=\{K\in\Kn:K\text{ is the convex hull of at most }n+1\text{ points}\}.
\end{gathered}
\]
The full-dimensional members of $\T_n$ are the simplices, and $\T_n$ is the
closure in $\Kn$ of the set of simplices (\Cref{lem:RS-equality}).

\begin{theorem}[Rogers--Shephard at every equality body]
\label{thm:RS}
Let $n\geq2$.  $\JRS(K)=0$ for $K\in\Kn$ if and only if $K\in\ZRS$.  Let
$K_0\in\ZRS$ and $r=n-\dim K_0$.  The local exponent of $\JRS$ at $K_0$ is
\[
\begin{array}{l|c}
\text{equality body}&\theta\\\hline
K_0\text{ a simplex }(r=0)&1\\[1mm]
1\leq r\leq n-1,\ K_0\in\T_n&1/(r+1)\\[1mm]
1\leq r\leq n-1,\ K_0\notin\T_n&1/r,
\end{array}
\]
and it is attained.  In the third line $m=n-r\geq2$, since segments lie in $\T_n$.
\end{theorem}

\paragraph{Loomis--Whitney in $\R^3$.}
For $K\in\Kt$ put
\[
\begin{gathered}
  \JLW(K)=\vol{\pi_{12}K}\,\vol{\pi_{13}K}\,\vol{\pi_{23}K}-\vol{K}^2,\\
  \ZLW=\{\text{boxes with edges parallel to the axes}\}
  \cup\Bigl\{K:\min_{i<j}\vol{\pi_{ij}K}=0\Bigr\},
\end{gathered}
\]
where the areas are two-dimensional and the boxes may have zero side lengths.
Write $\ELW(K)=d(K,\ZLW)$.

\begin{theorem}[Loomis--Whitney in $\R^3$ at every equality configuration]
\label{thm:LW}
$\JLW\geq0$ on $\Kt$, with equality exactly on $\ZLW$, and
\[
  \ELW(K)\leq 50\,\JLW(K)^{1/5}\qquad(K\in\Kt).
\]
The local exponents of $\JLW$ are
\begin{center}
\small
\begin{tabular}{@{}p{0.62\textwidth}cc@{}}
\toprule
equality configuration $K_0$ & dimensions of the $\pi_{ij}K_0$ & $\theta$\\
\midrule
box with three positive sides & $2,2,2$ & $1/3$\\
rectangle in a coordinate plane, with sides parallel to the axes & $1,1,2$ & $1/4$\\
two-dimensional set in a coordinate plane, not such a rectangle & $1,1,2$ & $1/2$\\
two-dimensional set in a plane containing exactly one coordinate axis & $1,2,2$ & $1$\\
segment parallel to a coordinate axis & $0,1,1$ & $1/5$\\
any other segment & $1,1,1$ & $1/3$\\
\bottomrule
\end{tabular}
\end{center}
where the dimensions of $\pi_{12}K_0,\pi_{13}K_0,\pi_{23}K_0$ are listed up to order.  Every local exponent is attained, and
the uniform exponent $1/5$ cannot be improved.
\end{theorem}

The list in \Cref{thm:LW} is the list of all members of $\ZLW$
(\Cref{lem:LW-classification}).

\subsection{Comments}
\label{subsec:comments}

\paragraph{The full-dimensional rows.}
At $r=0$ the exponent $1/n$ of \Cref{thm:BM} is the exponent of Diskant's
theorem~\cite{Diskant73}, and the estimate in that row is a form of his
theorem.  That $1/n$ cannot be improved is known; see \cite[Section~3]{Boroczky}
for the pair $K,-K$, and \cite[p.~7]{BoroczkyDe} for boxes with cut-off corners,
used there for the logarithmic Brunn--Minkowski inequality.  A truncated vertex
shows it at every full-dimensional equality pair (\Cref{subsec:BM-sharpness}).
  Likewise the exponent $1$ at
a simplex in \Cref{thm:RS} is the linear order of B\"or\"oczky's
theorem~\cite{Boroczky}, and the proof of the upper estimate in that row
derives it from his theorem (\Cref{prop:RS-estimates}).

\paragraph{The admissible class is part of the problem.}
Let $n=4$ and let $K_0=L_0$ be a rectangle with two positive sides parallel to
the axes, so that $r=2$.  In the class of axis-parallel boxes the local
exponent at $(K_0,L_0)$ is $4/(8+2)=2/5$ by \Cref{thm:boxes}, while in the
class of all compact convex sets it is $4/(16+2)=2/9$ by \Cref{thm:BM}.

\paragraph{The dimension of the equality body does not determine the exponent.}
In \Cref{thm:RS} with $n=3$, a planar triangle and a planar disk are both
two-dimensional equality bodies, with exponents $1/2$ and $1$.  In
\Cref{thm:LW} the three types of two-dimensional equality configuration have
exponents $1/4$, $1/2$ and $1$, and the two types of segment have exponents
$1/5$ and $1/3$.

\paragraph{The proofs.}
In each proof the deficit is compared with the product of two factors: a
volume factor, which vanishes at a degenerate equality configuration, and a
relative deficit, which measures the distance to the nondegenerate
extremizers.  The upper estimates bound the relative deficit below by a power
of the distance and the volume factor below by the widths that collapse; the
sharpness examples make both bounds tight at once.  For
convex bodies in \Cref{thm:BM} the second factor is controlled by an
estimate for the modulus of continuity of the difference of the support
functions of two normalized bodies (\Cref{thm:angular}), which is what
distinguishes the line $m=1$ from the line $m\geq2$.  For the
Loomis--Whitney inequality the second factor is controlled by a linear
comparison between the deficit and the volume missing from the enclosing box
(\Cref{lem:LW-product}), proved by the entropy method of~\cite{EFKY}.

\subsection{Organization}

\Cref{sec:preliminaries} collects elementary facts about widths,
normalizations and local exponents.  \Cref{sec:boxes} proves
\Cref{thm:boxes}, \Cref{sec:BM} proves \Cref{thm:BM}, \Cref{sec:RS} proves
\Cref{thm:RS} and \Cref{sec:LW} proves \Cref{thm:LW}.

\section{Preliminaries}
\label{sec:preliminaries}

\subsection{Widths}

For a nonempty compact convex set $C$ in a $k$-dimensional Euclidean space
$V$ the width function $w_C(u)=h_C(u)+h_C(-u)$ is the support function of
$C-C$.  It is therefore even, positively homogeneous of degree one and
subadditive: $w_C(u+v)\leq w_C(u)+w_C(v)$.

\begin{definition}[Principal widths]
\label{def:principal-widths}
For a nonempty compact convex set $C$ in a $k$-dimensional Euclidean space $V$
and $1\leq j\leq k$, put
\[
  w_j(C)=\min_{\substack{U\subseteq V\\ \dim U=k-j+1}}\
         \max_{\substack{u\in U\\ \abs{u}=1}} w_C(u).
\]
\end{definition}

\begin{lemma}
\label{lem:widths}
Let $C,K,L$ be nonempty compact convex sets in $\R^n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $w_1(C)\geq\cdots\geq w_n(C)$, $w_1(C)=\diam C$, $w_n(C)$ is the minimum
width of $C$, and exactly $\dim C$ of the numbers $w_j(C)$ are positive.
\item $\abs{w_K(u)-w_L(u)}\leq 2d(K,L)\abs{u}$ for all $u$, and
$\abs{w_j(K)-w_j(L)}\leq2d(K,L)$ for all $j$.
\item If $K\in\Kn$ then $1/n\leq\diam K\leq1$, and $\diam K\leq W(K)$ for
every $K$.
\item $\dfrac1{n!}\prod_{j=1}^n w_j(K)\leq\vol{K}\leq\prod_{j=1}^n w_j(K)$.
\item If $T$ is an invertible linear map with singular values
$a_1\geq\cdots\geq a_n$, and $z+TB_n\subseteq C\subseteq z'+\lambda TB_n$ for some
$z,z'\in\R^n$ and $\lambda\geq1$, where $B_n$ is the closed unit ball, then
$2a_j\leq w_j(C)\leq2\lambda a_j$ for every $j$.
\end{enumerate}
Statements (a), (b), (d) and (e) hold in any Euclidean space in place of $\R^n$.
\end{lemma}

\begin{proof}
(a) Every subspace of dimension $n-j+1$ contains a subspace of dimension
$n-j$, on which the maximum of $w_C$ is not larger; hence
$w_{j+1}(C)\leq w_j(C)$.  For $j=1$ the only subspace is $\R^n$ and the maximum
width is the diameter; for $j=n$ the subspaces are lines and $w_n(C)$ is the
minimum width.  If $\dim C=m$ and $V_C$ is the linear span of $C-C$, then
$w_C(u)=0$ exactly when $u\perp V_C$.  Hence $w_j(C)>0$ if and only if every
subspace of dimension $n-j+1$ contains a vector not orthogonal to $V_C$, that is,
if and only if $n-j+1>n-m$, or $j\leq m$.

(b) For every $z$, $\abs{h_K(u)-h_{L+z}(u)}\leq\dH(K,L+z)\abs{u}$, and widths
are invariant under translation.  Hence
$\abs{w_K(u)-w_L(u)}\leq2\dH(K,L+z)\abs{u}$, and we take the infimum over $z$.
Two functions on the unit sphere that differ by at most $\eta$ everywhere have
minimax values, over the same family of subspaces, that differ by at most
$\eta$.

(c) For a unit vector $u$, subadditivity and homogeneity give
$w_K(u)\leq\sum_i\abs{u_i}w_K(e_i)\leq W(K)$, so $\diam K\leq W(K)$.  If
$W(K)=1$ then also $\diam K\geq\max_iw_K(e_i)\geq1/n$.

(d) For the upper bound choose unit vectors $u_n,u_{n-1},\dots,u_1$ in turn.
When $u_{j+1},\dots,u_n$ have been chosen, a subspace $U_j$ of dimension
$n-j+1$ attaining the minimum in \Cref{def:principal-widths} meets the
$j$-dimensional orthogonal complement of $u_{j+1},\dots,u_n$ in a nonzero
vector, and we let $u_j$ be a unit vector there; then
$w_K(u_j)\leq w_j(K)$.  The vectors $u_1,\dots,u_n$ are orthonormal, and $K$
lies in a box with edges $w_K(u_j)\leq w_j(K)$ in these directions.

For the lower bound we induct on $n$; the case $n=1$ is an equality.  If
$\dim K<n$ both sides vanish by (a).  Otherwise let $v$ be the unit direction
of a diameter of $K$, of length $D=w_1(K)$, and let $K'$ be the orthogonal
projection of $K$ to $v^\perp$.  The length $\ell(y)$ of the fibre of $K$ over
$y\in K'$ is a concave function with maximum $D$, attained at some $y_0$.  For
$0\leq\lambda\leq1$ concavity gives $\ell\geq(1-\lambda)D$ on
$(1-\lambda)y_0+\lambda K'$, a set of $(n-1)$-volume
$\lambda^{n-1}\vol{K'}_{n-1}$.  Taking $\lambda=1-\tau/D$,
\[
  \vol{K}=\int_0^D\bigl\lvert\{\ell\geq\tau\}\bigr\rvert_{n-1}\,d\tau
  \geq\int_0^D\Bigl(1-\frac{\tau}{D}\Bigr)^{n-1}\vol{K'}_{n-1}\,d\tau
  =\frac Dn\,\vol{K'}_{n-1}.
\]
The $i$-th principal width of $K'$ in $v^\perp$ is a minimum over subspaces
of $v^\perp$ of dimension $n-i$, on which $w_{K'}=w_K$; these subspaces are
among those defining $w_{i+1}(K)$, so $w_i(K')\geq w_{i+1}(K)$.  The induction
hypothesis applied to $K'$ completes the proof.

(e) Widths are monotone under inclusion and invariant under translation, and
$w_{TB_n}(u)=2\abs{T^{\top}u}$.  By the Courant--Fischer minimax theorem for the symmetric matrix $TT^\top$, whose
eigenvalues are the $a_j^2$, $w_j(TB_n)=2a_j$, and $w_j(\lambda TB_n)=2\lambda a_j$.
\end{proof}

\subsection{Normalization}

\begin{lemma}
\label{lem:normalization}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $K\in\Kn$ and $L$ is a compact convex set with $W(L)>0$, then
$d\bigl(K,L/W(L)\bigr)\leq(1+2n)\,d(K,L)$.
\item Let $K$ be a compact convex set, let $u$ be a unit vector with at most
$j$ nonzero coordinates, put $s=w_K(u)$, and let $K'$ be the orthogonal
projection of $K$ onto $u^\perp$.  Then $\dH(K,K'+z)\leq s/2$ for some $z$, and
$\abs{W(K')-W(K)}\leq\sqrt j\,s$.  If moreover $W(K)=1$ and $W(K')>0$, then
$d\bigl(K,K'/W(K')\bigr)\leq(\sqrt j+\tfrac12)s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix $x_0\in L$.  The set $L/W(L)$ is a translate of
$x_0+(L-x_0)/W(L)$, whose Hausdorff distance from $L$ is at most
$\abs{1-1/W(L)}\diam L\leq\abs{W(L)-1}$ by \Cref{lem:widths}(c).  By
\Cref{lem:widths}(b),
$\abs{W(L)-1}=\abs{W(L)-W(K)}\leq\sum_i\abs{w_L(e_i)-w_K(e_i)}\leq2n\,d(K,L)$.

(b) After a translation, $K\subseteq\{x:\abs{\langle u,x\rangle}\leq s/2\}$, and
every point of $K$ lies within $s/2$ of its projection; so $\dH(K,K')\leq
s/2$.  Since $h_{K'}(v)=h_K(v-\langle v,u\rangle u)$,
\[
  \abs{w_{K'}(e_i)-w_K(e_i)}
  =\abs{w_K(e_i-u_iu)-w_K(e_i)}\leq w_K(u_iu)=\abs{u_i}\,s,
\]
and summing over $i$ gives $\abs{W(K')-W(K)}\leq s\norm{u}_1\leq\sqrt j\,s$.
Finally, as in (a), $K'/W(K')$ is within $\abs{W(K')-1}\diam K'/W(K')\leq
\sqrt j\,s$ of a translate of $K'$.
\end{proof}

\subsection{Local exponents}

\begin{lemma}
\label{lem:exponent-basics}
In the setting of \Cref{def:local-exponent}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $E\leq CJ^{\theta}$ holds on an open set $U$, then
$\theta(z')\geq\theta$ for every $z'\in U\cap\Z$.
\item If $d'$ is a second metric on $X$ with $c\,d\leq d'\leq C\,d$ for
constants $0<c\leq C$, then the local exponents for $d$ and for $d'$ coincide
at every point of $\Z$, and one is attained exactly when the other is.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Every $z'\in U\cap\Z$ has a ball around it inside $U$.  (b) The distances
to $\Z$ for $d$ and $d'$ differ by at most the factors $c$ and $C$, and the
balls for $d$ and $d'$ around a point are nested in each other up to the same
factors.
\end{proof}

\Cref{lem:exponent-basics}(a) gives the upper bound on the local exponent at a
point from upper bounds at nearby points: if every neighbourhood of
$z\in\Z$ contains equality points $z'$ with $\theta(z')\leq\vartheta$, then
$\theta(z)\leq\vartheta$.

\section{Brunn--Minkowski on boxes}
\label{sec:boxes}

In this section $n\geq2$ and $(a,b)$ ranges over $\Sigma\times\Sigma$ with the
distance $\max\{\norm{a-a'}_\infty,\norm{b-b'}_\infty\}$; $E$ is the distance to
$\Z=\{a=b\}\cup\bigcup_i\{a_i=b_i=0\}$.

\begin{remark}
\label{rem:box-metric}
For $a,b\in\Sigma$,
$\tfrac12\norm{a-b}_\infty\leq d\bigl(B(a),B(b)\bigr)\leq\sqrt n\,\norm{a-b}_\infty$.
Indeed $a_i$ and $b_i$ are the widths of $B(a)$ and $B(b)$ in the direction
$e_i$, so the first inequality is \Cref{lem:widths}(b); and the map
$x\mapsto(\min\{x_i,b_i\})_i$ sends $B(a)$ into $B(b)$ and moves each point
by at most $\abs{a-b}\leq\sqrt n\norm{a-b}_\infty$, and symmetrically.  By
\Cref{lem:exponent-basics}(b), the local exponents of \Cref{thm:boxes} are
therefore also the local exponents of the Brunn--Minkowski deficit on the
class of pairs of axis-parallel boxes in $\Kn$, with the distance of
\Cref{subsec:setting} and the equality comparators taken in the same class.
\end{remark}

\subsection{A factorization}

Put $m_i=\frac12(a_i+b_i)$, $s=\min_im_i$ and
$D_1=\max_i\abs{a_i-b_i}/2=\frac12\norm{a-b}_\infty$.  When every $m_i>0$ put
\[
  \rho_i=\frac{a_i-b_i}{a_i+b_i}\in[-1,1],
  \qquad
  R=\max_i\abs{\rho_i}.
\]
Then $a_i=m_i(1+\rho_i)$, $b_i=m_i(1-\rho_i)$, $\sum_im_i\rho_i=0$ because
$\sum_ia_i=\sum_ib_i$, and
\begin{equation}
  J(a,b)=\Bigl(\prod_im_i\Bigr)^{1/n}\,\beta(\rho),
  \qquad
  \beta(\rho)=1-\frac12\Bigl(\prod_i(1+\rho_i)^{1/n}+\prod_i(1-\rho_i)^{1/n}\Bigr).
  \label{eq:box-factorization}
\end{equation}

\begin{lemma}
\label{lem:box-AMGM}
Let $\rho\in[-1,1]^n$, and suppose $\sum_im_i\rho_i=0$ for some positive
weights $m_i$.  With $R=\max_i\abs{\rho_i}$,
\[
  \frac{R^2}{16n}\leq\beta(\rho)\leq8R^2 .
\]
\end{lemma}

\begin{proof}
For $x\in[0,2]^n$ with ordinary mean $\bar x$, the arithmetic--geometric mean
inequality applied to $\sqrt{x_1},\dots,\sqrt{x_n}$ gives
\begin{align*}
  \frac1n\sum_ix_i-\Bigl(\prod_ix_i\Bigr)^{1/n}
  &\geq\frac1n\sum_ix_i-\Bigl(\frac1n\sum_i\sqrt{x_i}\Bigr)^2
  =\frac1{2n^2}\sum_{i,j}\bigl(\sqrt{x_i}-\sqrt{x_j}\bigr)^2\\
  &\geq\frac1{16n^2}\sum_{i,j}(x_i-x_j)^2
  =\frac18\cdot\frac1n\sum_i(x_i-\bar x)^2,
\end{align*}
because $(x_i-x_j)^2=(\sqrt{x_i}-\sqrt{x_j})^2(\sqrt{x_i}+\sqrt{x_j})^2$ and
$(\sqrt{x_i}+\sqrt{x_j})^2\leq8$.  Apply this to $x_i=1+\rho_i$ and to
$x_i=1-\rho_i$, whose means are $1\pm\bar\rho$, and average:
\[
  \beta(\rho)\geq\frac18\cdot\frac1n\sum_i(\rho_i-\bar\rho)^2 .
\]
Since $\sum_im_i\rho_i=0$ with positive weights, $\max_i\rho_i\geq0\geq\min_i\rho_i$,
so the range of the $\rho_i$ is at least $R$, and the sum of the squared
deviations of the largest and the smallest $\rho_i$ from $\bar\rho$ is at
least $R^2/2$.  This proves the lower bound.

For the upper bound, if $R>1/2$ then $\beta(\rho)\leq1<4R^2$.  If
$R\leq1/2$, use $\log(1+x)\geq x-x^2$ for $\abs x\leq\frac12$ and
$e^t\geq1+t$:
\[
  \prod_i(1\pm\rho_i)^{1/n}
  =\exp\Bigl(\frac1n\sum_i\log(1\pm\rho_i)\Bigr)
  \geq\exp\Bigl(\pm\bar\rho-\frac1n\sum_i\rho_i^2\Bigr)
  \geq1\pm\bar\rho-R^2,
\]
and averaging the two signs gives $\beta(\rho)\leq R^2$.
\end{proof}

\begin{lemma}
\label{lem:box-distance}
$\min\{D_1,s\}\leq E(a,b)\leq2\min\{D_1,s\}$.  Moreover $J(a,b)=0$ if and only if
$(a,b)\in\Z$.
\end{lemma}

\begin{proof}
The distance from $(a,b)$ to $\{a=b\}$ is exactly $D_1$: for any $c\in\Sigma$,
$\max\{\norm{a-c}_\infty,\norm{b-c}_\infty\}\geq\frac12\norm{a-b}_\infty$, with
equality for $c=m\in\Sigma$.  To reach $\{a_i=b_i=0\}$ one must move $a_i$ and
$b_i$ to $0$, at cost at least $\max\{a_i,b_i\}\geq m_i$; and moving $a_i$ and
$b_i$ into another coordinate $j\neq i$ reaches this set at cost
$\max\{a_i,b_i\}\leq2m_i$.  Taking the minimum over $i$ gives the first
assertion.

If some $m_i=0$ then $a_i=b_i=0$, both sides of the definition of $J$ vanish,
and $(a,b)\in\Z$.  If every $m_i>0$, then \eqref{eq:box-factorization} and
\Cref{lem:box-AMGM} show that $J(a,b)=0$ if and only if $R=0$, that is,
$a=b$.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:boxes}}{Theorem 1.3}}

The zero set of $J$ is $\Z$ by \Cref{lem:box-distance}.  Fix
$(a^0,b^0)\in\Z$, let $r$ be the number of coordinates with
$a^0_i=b^0_i=0$, and let $\mu>0$ be half the least positive value of
$m^0_i=\frac12(a^0_i+b^0_i)$.  On a small enough neighbourhood of
$(a^0,b^0)$ the $n-r$ coordinates with $m^0_i>0$ satisfy $m_i\geq\mu$.  If
some $m_i=0$ then $E=0$, so we assume every $m_i>0$.  Since $m_i\leq1$,
\begin{equation}
  \Bigl(\prod_im_i\Bigr)^{1/n}\geq\mu^{(n-r)/n}s^{r/n},
  \qquad
  R\geq\max_im_i\abs{\rho_i}=D_1 .
  \label{eq:box-basic}
\end{equation}

\emph{Case 1: $a^0\neq b^0$.}  At least two coordinates of $a^0-b^0$ are
nonzero, since both vectors have sum one, so $n-r\geq2$; and $r\geq1$, since
otherwise $J(a^0,b^0)>0$ by \Cref{lem:box-distance}.  Let
$D_1^0=\frac12\norm{a^0-b^0}_\infty$ and shrink the neighbourhood so that
$D_1\geq D_1^0/2$.  By \eqref{eq:box-factorization}, \Cref{lem:box-AMGM},
\eqref{eq:box-basic} and \Cref{lem:box-distance},
\[
  J\geq\frac{\mu^{(n-r)/n}(D_1^0)^2}{64n}\,s^{r/n}
   \geq\frac{\mu^{(n-r)/n}(D_1^0)^2}{64n\,2^{r/n}}\,E^{r/n}.
\]
For sharpness, for small $t>0$ let $a^t,b^t$ have the value $t$ in the $r$
coordinates where $m^0_i=0$ and the values $(1-rt)a^0_i$, $(1-rt)b^0_i$ in
the others.  Then $(a^t,b^t)\to(a^0,b^0)$, the ratios $\rho_i$ do not depend
on $t$ (they are $0$ in the first $r$ coordinates), so $\beta(\rho)>0$ is
constant, and $\prod_im_i$ is a positive constant times $t^r$.  Hence
$J(a^t,b^t)$ is of order $t^{r/n}$.  Also $s=t$ and $D_1\geq D_1^0/2$ for small
$t$, so $E(a^t,b^t)\geq t$.  Therefore no estimate $E\leq CJ^{\theta}$ with
$\theta>n/r$ holds near $(a^0,b^0)$.

\emph{Case 2: $a^0=b^0$ and $n-r\geq2$.}  By \eqref{eq:box-factorization},
\Cref{lem:box-AMGM}, \eqref{eq:box-basic} and \Cref{lem:box-distance}, which
gives $D_1\geq E/2$ and $s\geq E/2$,
\[
  J\geq\frac{\mu^{(n-r)/n}}{16n}\,s^{r/n}D_1^2
   \geq\frac{\mu^{(n-r)/n}}{16n\,2^{2+r/n}}\,E^{2+r/n}.
\]
For sharpness, choose two coordinates $i\neq j$ with $m^0_i,m^0_j>0$, and for
small $t>0$ let
\[
  a^t=c^t+t(e_i-e_j),\qquad b^t=c^t-t(e_i-e_j),
\]
where $c^t$ has the value $t$ in the $r$ coordinates where $m^0_k=0$ and the
value $(1-rt)a^0_k$ in the others.  Then $(a^t,b^t)\to(a^0,b^0)$, the
midpoint is $c^t$, $R\leq t/\min\{c^t_i,c^t_j\}$ is of order $t$, and
$\prod_kc^t_k$ is of order $t^r$.  By \Cref{lem:box-AMGM},
$J(a^t,b^t)\leq Ct^{2+r/n}$.  Also $D_1=t$ and $s\geq\min\{t,\mu\}$, so
$E(a^t,b^t)\geq t$ for small $t$ by \Cref{lem:box-distance}.  Therefore no
estimate with $\theta>n/(2n+r)$ holds near $(a^0,b^0)$.

\emph{Case 3: $a^0=b^0$ and $n-r=1$.}  Then $a^0=b^0=e_k$ for some $k$, say
$k=1$.  Put $m^*=\max_{i\neq1}m_i$.  If $m^*=0$ then $a=b=e_1$ and there is nothing to
prove.  Otherwise $m_i\abs{\rho_i}\leq m^*R$ for $i\neq1$, and
$\abs{m_1\rho_1}=\abs{\sum_{i\neq1}m_i\rho_i}\leq(n-1)m^*R$, so
$D_1\leq(n-1)m^*R$.  Also $\prod_im_i\geq\mu m^*s^{n-2}=\mu m^*s^{r-1}$.  Hence,
using $m^*\leq1$,
\[
  J\geq\frac{(\mu m^*s^{r-1})^{1/n}}{16n}\cdot\frac{D_1^2}{(n-1)^2(m^*)^2}
   \geq\frac{\mu^{1/n}}{16n(n-1)^2}\,s^{(r-1)/n}D_1^2
   \geq\frac{\mu^{1/n}}{16n(n-1)^2\,2^{2+(r-1)/n}}\,E^{2+(r-1)/n}.
\]
For sharpness, every neighbourhood of $(e_1,e_1)$ contains the equality pairs
$(a,a)$ with $a=(1-\eps)e_1+\eps e_2$, which have two positive coordinates and
$r-1$ vanishing ones; by Case 2 their local exponent is $n/(2n+r-1)$.  By
\Cref{lem:exponent-basics}(a) the local exponent at $(e_1,e_1)$ is at most
$n/(2n+r-1)$.

In each case the lower bound on $J$ holds on a neighbourhood with the exponent
itself, so the local exponent is attained.  \qed

\section{Brunn--Minkowski for compact convex sets}
\label{sec:BM}

\subsection{Transport estimates}
\label{subsec:transport}

In \Cref{subsec:transport,subsec:angular}, $d\geq2$ is a dimension;
$P,Q\subset\R^d$ are convex bodies with $\vol P=\vol Q=1$, centroids at the
origin and diameters at most $D$, where $D\geq10$; $\alpha\in(0,\frac12]$ and
$w\in[\alpha,1-\alpha]$; and
\[
  Z=wP+(1-w)Q,\qquad \eps=\vol{Z}-1\geq0 .
\]
Every point of $P\cup Q$ has norm at most $D$, and so has every point of $Z$.

For a unit vector $u$, let $A$ and $B$ be the $(d-1)$-volumes of the sections
of $P$ and $Q$ by the hyperplanes $\{\langle u,\cdot\rangle=x\}$.  They are the
densities of the laws of $\langle u,X\rangle$ and $\langle u,Y\rangle$ for $X,Y$
uniform on $P,Q$, and by the Brunn--Minkowski inequality in dimension $d-1$
the functions $A^{1/(d-1)}$ and $B^{1/(d-1)}$ are concave on their support
intervals $I_A$ and $I_B$.  In particular $A$ and $B$ are continuous and
positive in the interiors, so the increasing transport
$T=F_B^{-1}\circ F_A$ between the two laws, where $F_A,F_B$ are the
distribution functions, is continuously differentiable in the interior of
$I_A$ with
\[
  T'(x)=A(x)/B(T(x)).
\]

\begin{lemma}[One-dimensional derivative budget]
\label{lem:derivative-budget}
With $H=4\alpha^{-d}$,
\[
  \int_{I_A}A\,\min\bigl\{(T'-1)^2,\abs{T'-1}\bigr\}\,dx\leq H\eps .
\]
\end{lemma}

\begin{proof}
The map $\varphi(x)=wx+(1-w)T(x)$ is increasing and continuously
differentiable in the interior of $I_A$, and the section of $Z$ at height
$\varphi(x)$ contains $wP_x+(1-w)Q_{T(x)}$, where $P_x$ and $Q_y$ denote
sections.  By the Brunn--Minkowski inequality in dimension $d-1$ and the
change of variables $y=\varphi(x)$,
\[
  \vol Z\geq\int A(x)\,\Phi(T'(x))\,dx,
  \qquad
  \Phi(a)=\bigl(w+(1-w)a\bigr)\bigl(w+(1-w)a^{-1/(d-1)}\bigr)^{d-1},
\]
where we used $B(T(x))=A(x)/T'(x)$.  Expanding the product, $\Phi(e^\sigma)$ is
a convex combination of exponentials $e^{c\sigma}$ whose exponents $c$ have mean
zero, and the exponent $c=1$ has weight $(1-w)w^{d-1}\geq\alpha^d$.  Since
$e^{y}-1-y\geq0$,
\[
  \Phi(a)-1\geq\alpha^d\,(a-1-\log a)\geq\frac{\alpha^d}4\min\{(a-1)^2,\abs{a-1}\}.
\]
For the last inequality write $a-1-\log a=\int_1^a(1-1/x)\,dx$: for $1\leq a\leq2$
the integrand is at least $(x-1)/2$; for $a\geq2$ the integral is at least
$\frac14+\frac{a-2}2\geq\frac{a-1}4$; for $a<1$ it equals
$\int_a^1(1/x-1)\,dx\geq\frac12(1-a)^2$.  Since $\int A=1$, the lemma follows.
\end{proof}

We use the triangular map of Knothe~\cite{Knothe}.
For an ordered orthonormal basis $f_1,\dots,f_d$ of $\R^d$ and convex bodies
$P',Q'$, the \emph{Knothe map} $S:P'\to Q'$ is defined inductively: its
$f_1$-coordinate is the increasing transport between the $f_1$-marginals of the
uniform probabilities on $P'$ and $Q'$, and, for each value $x_1$ of the first
coordinate, its remaining coordinates form the Knothe map, in the basis
$f_2,\dots,f_d$, from the section of $P'$ at $x_1$ to the section of $Q'$ at
the image of $x_1$.  It pushes the uniform probability on $P'$ forward to the uniform probability
on $Q'$: if $X$ is uniform on $P'$, the first coordinate of $S(X)$ has the
first marginal law of the uniform probability on $Q'$, and, by induction on the
dimension, given that the first coordinate of $X$ is $x_1$ the other coordinates
of $S(X)$ are uniform on the section of $Q'$ at the image of $x_1$, which is the
conditional law of the uniform probability on $Q'$.

\begin{lemma}[Density of the interpolation]
\label{lem:knothe-density}
Let $P',Q'\subset\R^k$ be convex bodies, $S$ a Knothe map from $P'$ to $Q'$,
and $X$ uniform on $P'$.  For $w\in(0,1)$ the law of $wX+(1-w)S(X)$ has a
density bounded by $\bigl(w\vol{P'}^{1/k}+(1-w)\vol{Q'}^{1/k}\bigr)^{-k}$.
\end{lemma}

\begin{proof}
For $k=1$ the law is uniform on an interval of length
$w\vol{P'}+(1-w)\vol{Q'}$.  Let $k\geq2$ and write $p^k=\vol{P'}$,
$q^k=\vol{Q'}$.  With $A,B$ the section volumes in the direction $f_1$ and $T$
the increasing transport of the probability densities $A/p^k$ and $B/q^k$, the
first coordinate $\varphi(X_1)=wX_1+(1-w)T(X_1)$ has density
$(A(x)/p^k)/(w+(1-w)T'(x))$ at $\varphi(x)$, and
$B(T(x))=q^kA(x)/(p^kT'(x))$.  Given $X_1=x$, the other coordinates are
uniform on a section of volume $A(x)$ and are mapped by a Knothe map onto a
section of volume $B(T(x))$, so by induction their conditional density is at
most $\bigl(wA(x)^{1/(k-1)}+(1-w)B(T(x))^{1/(k-1)}\bigr)^{-(k-1)}$.  The
product of the two bounds equals
\[
  \frac1{p^k}\,\prod_{i=1}^k\bigl(w+(1-w)\lambda_i\bigr)^{-1},
  \qquad
  \lambda_1=T'(x),\quad
  \lambda_2=\cdots=\lambda_k=\Bigl(\frac{q^k}{p^kT'(x)}\Bigr)^{1/(k-1)} .
\]
Since $\prod_i\lambda_i=(q/p)^k$, the inequality
$\prod_i(w+(1-w)\lambda_i)^{1/k}\geq w+(1-w)(\prod_i\lambda_i)^{1/k}$
(superadditivity of the geometric mean: by the arithmetic--geometric mean inequality,
$\prod_i(\frac{w}{w+(1-w)\lambda_i})^{1/k}+\prod_i(\frac{(1-w)\lambda_i}{w+(1-w)\lambda_i})^{1/k}
\leq\frac1k\sum_i\frac{w+(1-w)\lambda_i}{w+(1-w)\lambda_i}=1$) bounds this by
$p^{-k}(w+(1-w)q/p)^{-k}=(wp+(1-w)q)^{-k}$.
\end{proof}

\begin{lemma}[Displacement budget]
\label{lem:displacement-budget}
Let $S$ be a Knothe map from $P$ to $Q$ in any ordered orthonormal basis, $X$
uniform on $P$ and $Y=S(X)$.  Then
\[
  \mathbb E\abs{X-Y}^2\leq G\eps,
  \qquad
  G=d\bigl(12(2^{d-1}D)^2H+D^2/\alpha^2\bigr).
\]
Moreover, for every unit vector $u$, the increasing transport $T$ of the
$u$-marginals satisfies
\[
  \int_{I_A}A(x)\,(T(x)-x)^2\,dx\leq12(2^{d-1}D)^2H\eps .
\]
\end{lemma}

\begin{proof}
Put $R_0=2^{d-1}D$.  First fix $u$, let $I_A=[l,r]$, $x_0=\frac12(l+r)$ and
\[
  U(x)=T(x)-x-\bigl(T(x_0)-x_0\bigr).
\]
Since $T(x)-T(x_0)$ and $x-x_0$ have the same sign and absolute values at most
$D$, $\abs{U}\leq D$.  For $x_0\leq x\leq y\leq r$ write
$x=(1-\lambda)l+\lambda y$ with $\lambda\geq\frac12$; concavity of
$A^{1/(d-1)}$ and $A(l)\geq0$ give $A(y)\leq2^{d-1}A(x)$, so
$G_+(x)=\int_x^rA\leq R_0A(x)$.  Symmetrically $F_-(x)=\int_l^xA\leq R_0A(x)$
for $l\leq x\leq x_0$.  Integrating by parts on each side of $x_0$, where
$U(x_0)=0$ and $F_-(l)=G_+(r)=0$ (first on slightly smaller intervals, then in
the limit),
\[
  \int_l^{x_0}AU^2=-2\int_l^{x_0}F_-\,UU',
  \qquad
  \int_{x_0}^rAU^2=2\int_{x_0}^rG_+\,UU',
\]
and $U'=T'-1$.  Hence $I\defeq\int AU^2\leq2R_0\int A\abs U\abs{T'-1}$.  On
$\{\abs{T'-1}\leq1\}$ the Cauchy--Schwarz inequality and
\Cref{lem:derivative-budget} bound the integral by $\sqrt{IH\eps}$; on the
complement $\abs U\leq D$ and \Cref{lem:derivative-budget} bound it by $DH\eps$.
So $I\leq2R_0\sqrt{IH\eps}+2DR_0H\eps\leq\frac I2+2R_0^2H\eps+2R_0^2H\eps$, and
$I\leq8R_0^2H\eps\leq12R_0^2H\eps$.  Both marginals have mean zero, so
$T(x)-x$ has mean zero under $A$, and
$\int A(T(x)-x)^2\leq\int AU^2$.  This is the second assertion.

By \Cref{lem:knothe-density}, for every Knothe map $S$ from $P$ to $Q$ the law
of $wX+(1-w)S(X)$ is a probability measure on $Z$ with a density
$\varrho\leq1$, so $\int_Z(1-\varrho)=\eps$.  Consequently, for a fixed unit $u$,
the second moments of $\langle u,wX+(1-w)S(X)\rangle$ for two such maps differ
by at most $D^2\eps$.  For every coupling of the two uniform laws,
\[
  w(1-w)\,\mathbb E\langle u,X-Y\rangle^2
  =w\,\mathbb E\langle u,X\rangle^2+(1-w)\,\mathbb E\langle u,Y\rangle^2
   -\mathbb E\langle u,wX+(1-w)Y\rangle^2 ,
\]
and the first two terms depend only on the marginals.  Compare the given
Knothe map with a Knothe map whose first basis vector is $u$; for the latter,
$\langle u,X-Y\rangle=X_1-T(X_1)$.  Hence
$\mathbb E\langle u,X-Y\rangle^2\leq12R_0^2H\eps+D^2\eps/(w(1-w))$, and
$w(1-w)\geq\alpha/2\geq\alpha^2$.  Summing over the vectors of an orthonormal
basis proves the first assertion.
\end{proof}

\subsection{A direction-sensitive Hausdorff estimate}
\label{subsec:angular}

We regard support functions as functions on $\R^d$, positively homogeneous of
degree one, and write $\overline B_1$ for the closed unit ball.

\begin{theorem}[Angular Hausdorff estimate]
\label{thm:angular}
For every $d\geq2$, $D\geq10$ and $\alpha\in(0,\frac12]$ there is a constant
$\mathfrak h_d(D,\alpha)$, depending only on $d$, $D$ and $\alpha$, such that for
$P,Q,w$ as in \Cref{subsec:transport} and $g=h_P-h_Q$,
\[
  \sup_{\substack{x,y\in\overline B_1\\x\neq y}}
  \frac{\abs{g(x)-g(y)}^d}{\abs{x-y}}\leq\mathfrak h_d(D,\alpha)\,\eps .
\]
In particular $\dH(P,Q)^d\leq\mathfrak h_d(D,\alpha)\,\eps$.
\end{theorem}

The second assertion follows from the first with $y=0$.  The proof is by
induction on $d$.

\paragraph{Step A: the plane.}
Let $d=2$, and write support functions as functions of the angle $\phi$.
For planar convex bodies the mixed area is
$V(P,Q)=\frac12\int_0^{2\pi}(h_Ph_Q-h_P'h_Q')\,d\phi$.  For polygons,
$h_Q+h_Q''=\sum_j\ell_j(Q)\delta_{u_j}$ as a measure on the circle, where the
$u_j$ run over the outer normals of $P$ and $Q$ and $\ell_j(Q)$ is the length of
the edge of $Q$ with normal $u_j$ (zero if there is none); integrating by parts,
the integral equals $\frac12\sum_jh_P(u_j)\ell_j(Q)$ and, by symmetry,
$\frac12\sum_jh_Q(u_j)\ell_j(P)$.  A polygon $X$ has area
$\frac12\sum_jh_X(u_j)\ell_j(X)$, and $h_{P+Q}=h_P+h_Q$,
$\ell_j(P+Q)=\ell_j(P)+\ell_j(Q)$, so the average of the two sums is
$\frac12(\vol{P+Q}-\vol P-\vol Q)=V(P,Q)$.  For general bodies take
polygons $P_k\to P$ and $Q_k\to Q$ in the Hausdorff metric, all in a disc of
radius $R$ about the origin.  Then $h_{P_k}\to h_P$ uniformly, $\abs{h_{P_k}'}\leq R$
almost everywhere, and $\phi\mapsto h_{P_k}(\phi)+R\phi^2/2$ is convex on every
interval, since $h+h''\geq0$ in the sense of distributions and $\abs h\leq R$.
Uniform convergence of convex functions gives $h_{P_k}'\to h_P'$ wherever $h_P$
is differentiable, that is, almost everywhere; likewise for $Q_k$.  By dominated
convergence $\int h_{P_k}'h_{Q_k}'\,d\phi\to\int h_P'h_Q'\,d\phi$, and
$V(P_k,Q_k)\to V(P,Q)$ because $V(P,Q)=\frac12(\vol{P+Q}-\vol P-\vol Q)$.  Extend $V$ bilinearly to differences of
support functions, and put $g=h_P-h_Q$ and $h=\frac12(h_P+h_Q)$.  Then
$V(g,h)=\frac12(\vol P-\vol Q)=0$, and since
$\vol Z=w^2+(1-w)^2+2w(1-w)V(P,Q)$,
\[
  -V(g,g)=2V(P,Q)-2=\frac{\eps}{w(1-w)} .
\]
In Fourier series, $V(f,f)=\pi\sum_k(1-k^2)\abs{\hat f_k}^2$.  Put
$N_g=\pi\sum_{\abs k\geq2}(k^2-1)\abs{\hat g_k}^2$, so that
$-V(g,g)=N_g-\pi\hat g_0^2$.  From $V(g,h)=0$ and the Cauchy--Schwarz
inequality, $\pi\abs{\hat g_0}\hat h_0\leq\sqrt{N_gN_h}$; and
$\pi\hat h_0^2-N_h=V(h,h)=\vol{\tfrac12(P+Q)}\geq1$.  Hence
$\pi\hat g_0^2\leq N_g(1-1/(\pi\hat h_0^2))$,
$-V(g,g)\geq N_g/(\pi\hat h_0^2)$, and, since $0<\hat h_0\leq D$,
\[
  N_g\leq\pi D^2\,\frac{\eps}{w(1-w)}\leq\frac{2\pi D^2}{\alpha}\,\eps .
\]
The terms of $g$ with $\abs k=1$ are $\langle z,(\cos\phi,\sin\phi)\rangle$ for
a vector $z$, and $\tilde g=g-\langle z,\cdot\rangle$ is the difference of the
support functions of $P$ and $Q+z$.  Since $k^2\leq\frac43(k^2-1)$ for
$\abs k\geq2$, $\int\abs{\tilde g'}^2\leq\frac83N_g$.  The function $\tilde
g-\hat g_0$ has mean zero and so vanishes somewhere, whence
\[
  t_0\defeq\sup\abs{\tilde g}\leq\abs{\hat g_0}+\sqrt{2\pi}\Bigl(\int\abs{\tilde g'}^2\Bigr)^{1/2}\leq5\sqrt{N_g},
  \qquad
  \abs{\tilde g(\phi_1)-\tilde g(\phi_2)}\leq2\sqrt{N_g}\,\abs{\phi_1-\phi_2}^{1/2}.
\]
Thus $\dH(P,Q+z)=t_0$.  Also $\abs z\leq\frac1\pi\int\abs g\leq4D$ and so
$t_0\leq6D$.  By the mixed-area formula with $h_B\equiv1$, a planar convex body $C$
satisfies $\vol{C+tB}=\vol C+t\int_0^{2\pi}h_C\,d\phi+\pi t^2$, and
$\int_0^{2\pi}h_C\,d\phi=\int_0^\pi w_C\,d\phi\leq\pi\diam C$; applying this to
$P$ and $Q+z$,
$\vol{P\triangle(Q+z)}\leq2(\pi Dt_0+\pi t_0^2)\leq14\pi Dt_0$; since the
centroids of $P$ and $Q+z$ are $0$ and $z$ and every point of $P\cup(Q+z)$ has
norm at most $5D$,
\[
  \abs z\leq\int_{P\triangle(Q+z)}\abs x\,dx\leq70\pi D^2t_0\leq1100D^2\sqrt{N_g}.
\]
If $f$ is a function on the circle with $\sup\abs f\leq\sigma$ and
$\abs{f(\phi_1)-f(\phi_2)}\leq\kappa\abs{\phi_1-\phi_2}^{1/2}$, its extension
of degree one satisfies
$\abs{F(x)-F(y)}\leq(\sqrt2\sigma+\sqrt\pi\kappa)\abs{x-y}^{1/2}$ on
$\overline B_1$: for $\abs y\leq\abs x$ write
$F(x)-F(y)=(\abs x-\abs y)f(\hat x)+\abs y(f(\hat x)-f(\hat y))$ and use
$\abs{x-y}\leq2$ and that the angle between $\hat x$ and $\hat y$ is at most
$\pi\abs{x-y}/\abs x$.  Applying this to $\tilde g$, and adding the linear
function $\langle z,\cdot\rangle$, whose $\frac12$-Hölder constant on
$\overline B_1$ is at most $\sqrt2\abs z$, we get
$\abs{g(x)-g(y)}\leq1700D^2\sqrt{N_g}\,\abs{x-y}^{1/2}$ on $\overline B_1$.
Hence the theorem holds for $d=2$ with
$\mathfrak h_2(D,\alpha)=2\cdot10^7D^6/\alpha$.

\paragraph{Notation for $d\geq3$.}
Let $d\geq3$, assume the theorem in dimension $j=d-1$, and put
\[
  \rho=\frac1{4D^{d-1}},\qquad \nu=\frac{\rho}{\sqrt d},\qquad a_*=\nu^{d-1},
  \qquad D'=\frac D\nu,\qquad \alpha'=\frac{\alpha\nu}{2D}.
\]
Every marginal density of $P$ is at most $D^{d-1}$, the largest volume of a
$(d-1)$-dimensional section of a set of diameter at most $D$.  So in every
direction $v$, at most half of the mass of $P$ lies within $1/(2D^{d-1})$ of
the supporting hyperplane, and the centroid, which is the origin, is at
distance at least $\frac12\cdot\frac1{2D^{d-1}}=\rho$ from it.  Hence
$\rho\overline B_1\subseteq P$, and likewise $\rho\overline B_1\subseteq Q$.
Consequently every section of $P$ or $Q$ at a height $\abs x\leq\rho/2$
contains a $(d-1)$-ball of radius $\frac{\sqrt3}2\rho$, hence a cube of side
$\rho/\sqrt d$, and has volume at least $a_*$; and every section has volume at
most $D^j$.

\paragraph{Step B: sections.}
\begin{lemma}
\label{lem:sections}
Let $d\geq3$ and assume \Cref{thm:angular} in dimension $d-1$.  There is a
constant $S_d(D,\alpha)$, depending only on $d$, $D$ and $\alpha$, such that for
every unit vector $u$, with $A$ and $T$ as in \Cref{subsec:transport},
\[
  \int_{-\rho/4}^{\rho/4}A(x)\,\dH\bigl(P_x,Q_{T(x)}\bigr)^{d-1}\,dx\leq S_d(D,\alpha)\,\eps,
\]
where the sections $P_x$ and $Q_y$ are regarded as subsets of $\R^d$.
\end{lemma}

\begin{proof}
Let $S$ be a Knothe map from $P$ to $Q$ whose first basis vector is $u$, $X$
uniform on $P$ and $Y=S(X)$.  Given $\langle u,X\rangle=x$, the vector $X$ is
uniform on $P_x$ and $Y$ is uniform on $Q_{T(x)}$.  Let $c_P(x)$ and
$c_Q(T(x))$ be the centroids of these sections, points of $\R^d$.  By
conditional Jensen and \Cref{lem:displacement-budget},
\begin{equation}
  \int A(x)\,\abs{c_P(x)-c_Q(T(x))}^2\,dx\leq\mathbb E\abs{X-Y}^2\leq G\eps .
  \label{eq:centroid-budget}
\end{equation}

Let $x$ be such that $\abs x\leq\rho/4$ and $\abs{T(x)}\leq\rho/2$.  Put
$\mathsf a=A(x)^{1/j}$ and $\mathsf c=B(T(x))^{1/j}$, both in $[\nu,D]$, and let
$\tilde P=(P_x-c_P(x))/\mathsf a$ and $\tilde Q=(Q_{T(x)}-c_Q(T(x)))/\mathsf c$,
regarded in $u^\perp$.  They have volume one, centroid zero and diameter at
most $D'$, and
\[
  wP_x+(1-w)Q_{T(x)}=(w\mathsf a+(1-w)\mathsf c)\bigl(w_x\tilde P+(1-w_x)\tilde Q\bigr)+\text{const},
  \qquad w_x=\frac{w\mathsf a}{w\mathsf a+(1-w)\mathsf c}\in[\alpha',1-\alpha'] .
\]
For every $x$ in the interior of $I_A$ define $\tilde P,\tilde Q,w_x$ in the
same way and put $\eps_x=\vol{w_x\tilde P+(1-w_x)\tilde Q}_j-1\geq0$.  Repeating
the computation in the proof of \Cref{lem:derivative-budget} with this extra
factor gives $\vol Z\geq\int A\,\Phi(T')(1+\eps_x)\geq1+\int A\eps_x$, so
\begin{equation}
  \int A\,\eps_x\,dx\leq\eps .
  \label{eq:section-excess}
\end{equation}
For our $x$, by the induction hypothesis,
$\dH(\tilde P,\tilde Q)^j\leq\mathfrak h_j(D',\alpha')\eps_x$, and
\[
  \dH\bigl(P_x,Q_{T(x)}\bigr)
  \leq\abs{c_P(x)-c_Q(T(x))}+\mathsf a\,\dH(\tilde P,\tilde Q)+\abs{\mathsf a-\mathsf c}\,D',
\]
since every point of $\tilde Q$ has norm at most $D'$.  Here
$\mathsf a/\mathsf c=T'(x)^{1/j}$ and $\mathsf c\leq D$, and for $j\geq2$ and
$\lambda>0$ one has $\abs{\lambda^{1/j}-1}^j\leq\min\{(\lambda-1)^2,\abs{\lambda-1}\}$
(for $\lambda\geq1$ use $\lambda^{1/j}-1\leq\min\{(\lambda-1)^{1/j},\lambda-1\}$; for
$\lambda<1$ use $0\leq1-\lambda^{1/j}\leq1-\lambda$).  Raise to the power $j$
using $(x_1+x_2+x_3)^j\leq3^{j-1}(x_1^j+x_2^j+x_3^j)$ and integrate against $A$:
by \eqref{eq:centroid-budget} and
$\abs{c_P(x)-c_Q(T(x))}\leq2D$, by \eqref{eq:section-excess}, and by
\Cref{lem:derivative-budget}, the integral over these $x$ is at most
\[
  3^{j-1}\Bigl((2D)^{j-2}G+D^j\mathfrak h_j(D',\alpha')+(DD')^jH\Bigr)\eps .
\]
The remaining $x$ with $\abs x\leq\rho/4$ have $\abs{T(x)-x}>\rho/4$, so their $A$-mass is at most $16G\eps/\rho^2$, because
$\langle u,X-Y\rangle=\langle u,X\rangle-T(\langle u,X\rangle)$ for our Knothe map and so
$\int A(x)(T(x)-x)^2\,dx\leq\mathbb E\abs{X-Y}^2\leq G\eps$ by
\Cref{lem:displacement-budget}, and
there $\dH(P_x,Q_{T(x)})\leq2D$.  This proves the lemma with
$S_d=3^{j-1}\bigl((2D)^{j-2}G+D^j\mathfrak h_j(D',\alpha')+(DD')^jH\bigr)+16(2D)^jG/\rho^2$.
\end{proof}

\paragraph{Step C: a uniform bound.}
Let $u$ be a unit vector with $g(u)=\eta>0$, and let $p\in P$ with
$\langle u,p\rangle=h_P(u)$; then $\langle u,p\rangle\geq\rho$, so $p\neq0$.  Take
a unit vector $v_0\perp p$; then $\rho v_0\in P$.  Since $\eta\leq2D$, the
number $\lambda_1=\min\{\eta/(4D),\frac14\}$ is at least $\eta/(8D)$.  For
$0\leq\lambda\leq\lambda_1$ the point $y_\lambda=p+\lambda(\rho v_0-p)\in P$ satisfies
$\langle u,y_\lambda\rangle\geq h_P(u)-2D\lambda\geq h_Q(u)+\eta/2$ and
$\langle v_0,y_\lambda\rangle=\lambda\rho$.  Apply \Cref{lem:sections} with first
direction $v_0$: for $0\leq x\leq\lambda_1\rho\leq\rho/4$ the section $P_x$
contains a point at height at least $h_Q(u)+\eta/2$ in the direction $u$, so
it is at Hausdorff distance at least $\eta/2$ from every subset of $Q$, and
$A(x)\geq a_*$.  Hence $\lambda_1\rho\,a_*(\eta/2)^{d-1}\leq S_d\eps$, and
\begin{equation}
  \sup_{\abs u=1}\abs{g(u)}^d\leq\frac{2^{d+2}D\,S_d}{a_*\rho}\,\eps\eqqcolon S'_d\,\eps ,
  \label{eq:uniform-bound}
\end{equation}
the case $g(u)<0$ following by exchanging $P$ and $Q$ (and $w$ and $1-w$).

\paragraph{Step D: the angular improvement.}
If $g\equiv0$ there is nothing to prove.  Otherwise put
\[
  N=\max_{\substack{x,y\in\overline B_1\\x\neq y}}\frac{\abs{g(x)-g(y)}}{\abs{x-y}^{1/d}},
\]
a maximum because $g$ is Lipschitz and the quotient tends to zero on the
diagonal.  A maximizing pair $(x,y)$ has $\max\{\abs x,\abs y\}=1$, since
otherwise multiplying both points by a factor larger than one would increase the
quotient.  Put $\ell=\abs{x-y}$, $z=N\ell^{1/d}=\abs{g(x)-g(y)}$ and
$\ell_0=\rho/(10^5D)$.  Since $\abs{g(v)}\leq\abs v\sup_{\abs u=1}\abs{g(u)}$, if
$\ell\geq\ell_0$ then $N^d=z^d/\ell\leq2^dS'_d\eps/\ell_0$ by
\eqref{eq:uniform-bound}.

Suppose $\ell<\ell_0$, and let $e=(y-x)/\ell$.  The function
$\psi=\sgn(g)\,(\abs g-z/8)_+$ on the segment $[x,y]$ differs from $g$ by at most
$z/8$, so its increment along the segment is at least $3z/4$; it is Lipschitz
and its derivative vanishes almost everywhere on $\{\abs g<z/8\}$.  Hence there is
a point $x_1\in[x,y]$ at which $h_P$ and $h_Q$ are differentiable in the
direction $e$ and
\[
  \abs{g(x_1)}\geq z/8,\qquad \abs{\partial_eg(x_1)}\geq z/(2\ell).
\]
Then $x_1\neq0$; put $u=x_1/\abs{x_1}$.  By homogeneity $g(u)=g(x_1)/\abs{x_1}$
and $\partial_eg(u)=\partial_eg(x_1)$.  Exchanging $P$ and $Q$ if necessary, we may
assume $g(u)\geq z/8$.  The one-sided derivative of $h_P$ at $u$ in a
direction $e$ is the maximum of $\langle e,p\rangle$ over the face of $P$ with
outer normal $u$ (if $p$ lies in that face then $h_P(u+te)-h_P(u)\geq t\langle e,p\rangle$; if $p_t$
attains $h_P(u+te)$ then $h_P(u+te)-h_P(u)\leq t\langle e,p_t\rangle$, and every
limit point of $p_t$ as $t\downarrow0$ lies in the face); since $h_P$ is differentiable at $u$ in the direction $e$,
this face lies in a hyperplane $\{\langle e,\cdot\rangle=\text{const}\}$, and the
same holds for $Q$.  Hence there are $p\in P$ and $q_0\in Q$ with
$\langle u,p\rangle=h_P(u)$, $\langle u,q_0\rangle=h_Q(u)$ and
$\abs{\langle e,q_0-p\rangle}=\abs{\partial_eg(u)}\geq z/(2\ell)$.  Also
$\langle u,p-q_0\rangle=g(u)=g(u)-g(0)\leq N$, and $N\leq z/(4\ell)$ because
$\ell^{1-1/d}\leq\frac14$.  So the component of $q_0-p$ orthogonal to $u$ has
length at least $z/(2\ell)-N\geq z/(4\ell)$.  Let $v_0$ be the unit vector in
its direction, so $v_0\perp u$ and $\langle v_0,q_0-p\rangle\geq z/(4\ell)$.

Put $a=256\ell$.  On the ball of radius $2$, homogeneity gives
$\abs{g(x')-g(y')}\leq2N\abs{x'-y'}^{1/d}$.  Since $q_0\in Q$,
\[
  h_P(u+av_0)\geq\langle u+av_0,q_0\rangle+g(u+av_0)
  \geq\langle u+av_0,q_0\rangle+g(u)-2Na^{1/d},
\]
and with $\langle u,q_0\rangle+g(u)=\langle u,p\rangle$,
\[
  h_P(u+av_0)-\langle u+av_0,p\rangle
  \geq a\langle v_0,q_0-p\rangle-2Na^{1/d}
  \geq64z-2\cdot256^{1/d}z\geq50z,
\]
where the last step uses $d\geq3$.  Let $p^*\in P$ attain $h_P(u+av_0)$.
Since $\langle u,p^*\rangle\leq\langle u,p\rangle$, we get
$a\langle v_0,p^*-p\rangle\geq50z$ and
$0\leq\langle u,p-p^*\rangle\leq a\langle v_0,p^*-p\rangle$.  Put
\[
  \sigma=\frac{z}{4096\,\ell\,\langle v_0,p^*-p\rangle}\leq\frac1{800},
  \qquad p'=(1-\sigma)p+\sigma p^*\in P .
\]
Then $\langle v_0,p'-p\rangle=z/(4096\ell)$ and
$\langle u,p-p'\rangle\leq\sigma a\langle v_0,p^*-p\rangle=z/16$.  Every point
$y'$ of the segment $[p,p']$ therefore satisfies
$\langle u,y'\rangle\geq h_P(u)-z/16=h_Q(u)+g(u)-z/16\geq h_Q(u)+z/16$.

For a vector $w'\perp u$, writing $\pi$ for the orthogonal projection onto
$p^\perp$,
\[
  \abs{\pi w'}^2=\abs{w'}^2-\frac{\langle p,w'\rangle^2}{\abs p^2}
  \geq\abs{w'}^2\Bigl(1-\frac{\abs p^2-\langle u,p\rangle^2}{\abs p^2}\Bigr)
  =\frac{\langle u,p\rangle^2}{\abs p^2}\abs{w'}^2\geq\frac{\rho^2}{D^2}\abs{w'}^2,
\]
because $\abs{\langle p,w'\rangle}=\abs{\langle p-\langle u,p\rangle u,w'\rangle}$.
Applying this to the component of $p'-p$ orthogonal to $u$, which has length at
least $z/(4096\ell)$, and subtracting the component along $u$, of length at most
$z/16$,
\[
  \abs{\pi(p'-p)}\geq\frac{\rho z}{4096D\ell}-\frac z{16}\geq\frac{\rho z}{8192D\ell},
\]
since $\ell\leq\rho/(512D)$.  Let $v$ be the unit vector in the direction of
$\pi(p'-p)$.  Then $\langle v,p\rangle=0$, so $\langle v,\cdot\rangle$ takes every
value in $[0,L_1]$ on $[p,p']$, where $L_1=\rho z/(8192D\ell)$; and $L_1\leq\rho/4$
because $z\leq2D\ell$, $g$ being $2D$-Lipschitz.  Apply \Cref{lem:sections}
with first direction $v$: for $0\leq x\leq L_1$ the section $P_x$ contains a
point of $[p,p']$, so $\dH(P_x,Q_{T(x)})\geq z/16$, and $A(x)\geq a_*$.  Hence
\[
  S_d\eps\geq a_*\,\frac{\rho z}{8192D\ell}\Bigl(\frac z{16}\Bigr)^{d-1},
  \qquad
  N^d=\frac{z^d}{\ell}\leq\frac{8192D\cdot16^{d-1}S_d}{a_*\rho}\,\eps .
\]
Combining the two cases proves \Cref{thm:angular} in dimension $d$ with
$\mathfrak h_d(D,\alpha)=\max\{2^dS'_d/\ell_0,\ 8192D\cdot16^{d-1}S_d/(a_*\rho)\}$, which
depends only on $d$, $D$ and $\alpha$.  \qed

\subsection{Affine normalization of the midpoint}
\label{subsec:transfer}

\begin{lemma}
\label{lem:max-simplex}
Let $C\subset\R^k$ be a compact convex set of dimension $k$.  There are an
invertible linear map $T$ and a point $z$ with
$z+TB_k\subseteq C\subseteq z+k^2TB_k$.  If $a_1\geq\cdots\geq a_k$ are the
singular values of $T$, then $2a_i\leq w_i(C)\leq2k^2a_i$ and
\[
  \vol C\geq\omega_ka_1\cdots a_k\geq\frac{\omega_k}{(2k^2)^k}\prod_{i=1}^kw_i(C),
\]
where $\omega_k=\vol{B_k}$.
\end{lemma}

\begin{proof}
Let $\Delta_C\subseteq C$ be a simplex of maximal volume, and let $\phi$ be an
affine map taking $\Delta_C$ to a regular simplex $\Delta$ with centroid $0$ and
inradius $1$, whose vertices $v_0,\dots,v_k$ have norm $k$.  The barycentric
coordinates with respect to $\Delta$ are
$\beta_i(x)=(1+\langle x,v_i\rangle/k)/(k+1)$.  Replacing the vertex $v_i$ of
$\Delta$ by a point $x\in\phi(C)$ produces a simplex in $\phi(C)$ of volume
$\abs{\beta_i(x)}\vol\Delta$, so $\abs{\beta_i(x)}\leq1$ by maximality.  Hence
$\phi(C)\subseteq\{x:\langle x,v_i\rangle\leq k^2\text{ for all }i\}=-k\Delta$,
whose vertices $-kv_i$ have norm $k^2$, and so $B_k\subseteq\Delta\subseteq
\phi(C)\subseteq k^2B_k$.  Let $T$ be the linear part of $\phi^{-1}$.  The rest
follows from \Cref{lem:widths}(e) and $\vol{TB_k}=\omega_k\prod_ia_i$.
\end{proof}

For $(K,L)\in\Kn\times\Kn$ we write $M=\frac12(K+L)$, $q=d(K,L)$, $b=w_2(M)$,
$s=w_n(M)$, and, when $\dim M=n$, $\delta=\JBM(K,L)/\vol M^{1/n}$.  Note that
$W(M)=1$, so $b\leq1$ and $\diam M\leq1$.  Put $\gamma=1/(16n^4)$,
\[
  D_n=\max\Bigl\{10,\ \frac{4n^2}{\gamma\,\omega_n^{1/n}}\Bigr\},
  \qquad
  \alpha_n=\frac\gamma2 .
\]

\begin{proposition}
\label{prop:key-estimate}
Let $n\geq2$.  There is a constant $C_n$, depending only on $n$, such that
every $(K,L)\in\Kn\times\Kn$ with $\dim M=n$ satisfies
\[
  q^n\leq C_n\,b\,\delta,
  \qquad
  \JBM(K,L)\geq c_n\,\frac{q^n}{b}\Bigl(\prod_{i=1}^nw_i(M)\Bigr)^{1/n},
  \qquad c_n=\frac{\omega_n^{1/n}}{2n^2C_n}.
\]
One may take
$C_n=\max\bigl\{[12n^2(1+2n)D_n^n]^n\,4n\,\mathfrak h_n(D_n,\alpha_n),\ 2(12n^3)^n/\gamma\bigr\}$.
\end{proposition}

\begin{proof}
By \Cref{lem:max-simplex} there are $T$ and a translation with
$TB_n\subseteq M\subseteq n^2TB_n$; let $a_1\geq\cdots\geq a_n$ be the singular
values of $T$.  Then $a_1\leq\frac12\diam M\leq\frac12$ and $a_2\leq b/2$.

\emph{Large deficit: $\delta>\gamma/2$.}  Let $\zeta$ be a first left singular
vector of $T$, so that $\abs{T^{\top}u}\leq a_2$ for unit $u\perp \zeta$.  For such
$u$, $w_K(u)\leq w_K(u)+w_L(u)=2w_M(u)\leq2n^2\cdot2a_2\leq2n^2b$.  Hence the
orthogonal projection of $K$ onto $\zeta^\perp$ has all its widths, and so its
diameter, at most $2n^2b$, and after a translation $K$ is within Hausdorff
distance $2n^2b$ of its projection $I_K$ onto the line $\R \zeta$; likewise for $L$.
By \Cref{lem:widths}(b), $\abs{W(I_K)-W(I_L)}\leq\abs{W(I_K)-W(K)}+\abs{W(L)-W(I_L)}\leq8n^3b$,
and $W$ of a segment parallel to $\zeta$ is its length times $\norm \zeta_1\geq1$; so
the lengths of $I_K$ and $I_L$ differ by at most $8n^3b$, and
$d(I_K,I_L)\leq4n^3b$.  Hence $q\leq4n^2b+4n^3b\leq12n^3b$ and, as $b\leq1$,
\[
  q^n\leq(12n^3)^nb\leq\frac{2(12n^3)^n}{\gamma}\,b\,\delta .
\]

\emph{Small deficit: $\delta\leq\gamma/2$.}  Put $K'=T^{-1}K$, $L'=T^{-1}L$ and
$M'=T^{-1}M$, so that $B_n\subseteq M'\subseteq n^2B_n$ after a translation,
and let $v_*,p_*,l_*$ be the volume radii $\vol{\cdot}^{1/n}$ of $M',K',L'$.
The ratio $\delta$ is unchanged by $T^{-1}$, so $p_*+l_*=2v_*(1-\delta)$; and
$\omega_n^{1/n}\leq v_*\leq n^2\omega_n^{1/n}\leq2n^2$.  Since
$K'+L'=2M'$, $\diam K'\leq4n^2$; and since $\diam K\geq1/n$
(\Cref{lem:widths}(c)) and $\norm T\leq\frac12$, $\diam K'\geq2/n$; likewise
for $L'$.

We claim $p_*,l_*\geq\gamma v_*$.  If $l_*\geq v_*$, let $\sigma\subseteq K'$ be
a segment of length at least $1/n$; then $2M'\supseteq L'+\sigma$, and
$\vol{L'+\sigma}=\vol{L'}+\abs\sigma\,\vol{\proj_{\sigma^\perp}L'}_{n-1}\geq
\vol{L'}(1+\abs\sigma/\diam L')$, so
$(2v_*)^n\geq(1+\frac1{4n^3})l_*^n$.  As $(1+x)^{-1/n}\leq1-x/(2n)$ for
$0\leq x\leq1$, $l_*\leq2v_*(1-2\gamma)$ and
$p_*=2v_*(1-\delta)-l_*\geq2v_*(2\gamma-\delta)\geq\gamma v_*$.  If $l_*<v_*$,
then $p_*>v_*(1-2\delta)\geq\gamma v_*$.  The bound for $l_*$ is symmetric.

Let $P=(K'-c_{K'})/p_*$ and $Q=(L'-c_{L'})/l_*$, where $c_{K'},c_{L'}$ are the
centroids.  They have volume one, centroid zero and diameter at most
$4n^2/(\gamma v_*)\leq D_n$, and $M'$ is a translate of
$\frac{p_*+l_*}2\bigl(wP+(1-w)Q\bigr)$ with $w=p_*/(p_*+l_*)\in[\alpha_n,1-\alpha_n]$.
The excess of $wP+(1-w)Q$ is
\[
  \eps=\Bigl(\frac{v_*}{v_*(1-\delta)}\Bigr)^n-1=(1-\delta)^{-n}-1\leq4n\delta ,
\]
since $2n\delta\leq1$.  Let $N$ be the quotient of \Cref{thm:angular} for
$g=h_P-h_Q$ in dimension $n$, so that $N^n\leq\mathfrak h_n(D_n,\alpha_n)\eps$.

Let $e$ be a first right singular vector of $T$, so that for every unit $u$
we can write $T^{\top}u=te+v'$ with $v'\perp e$, $\abs{v'}\leq a_2$ and
$\abs t\leq a_1\leq\frac12$.  Let $c=w_P(e)/w_Q(e)$ and choose $z_1$ so that
\[
  f=h_P-c\,h_Q-z_1\langle e,\cdot\rangle
\]
vanishes at $\pm e$; by homogeneity $f$ vanishes on $\R e$.  Since
$\abs{w_P(e)-w_Q(e)}=\abs{g(e)+g(-e)}\leq2N$ and $w_Q(e)\geq D_n^{1-n}$ (as
$1=\vol Q\leq w_Q(e)D_n^{n-1}$), we get $\abs{c-1}\leq2ND_n^{n-1}$.  Hence for
unit $u$, writing $f=g+(1-c)h_Q-z_1\langle e,\cdot\rangle$,
\[
  \abs{f(T^{\top}u)}=\abs{f(te+v')-f(te)}
  \leq N\abs{v'}^{1/n}+\abs{1-c}\,D_n\abs{v'}
  \leq3D_n^nNa_2^{1/n},
\]
using that $te$ and $te+v'$ lie in $\overline B_1$ and $a_2\leq1$.  Now
$h_K(u)=p_*h_P(T^{\top}u)+\langle u,y_K\rangle$ and
$h_L(u)=l_*h_Q(T^{\top}u)+\langle u,y_L\rangle$ for some $y_K,y_L$, so with
$c'=p_*c/l_*$ there is $y$ such that
$h_K(u)-h_{c'L+y}(u)=p_*f(T^{\top}u)$.  Since $p_*\leq2v_*\leq4n^2$,
$d(K,c'L)\leq12n^2D_n^nNa_2^{1/n}$.  Finally
$\abs{c'-1}=\abs{W(c'L)-W(K)}\leq2n\,d(K,c'L)$ and
$d(c'L,L)\leq\abs{c'-1}\diam L\leq\abs{c'-1}$, so
\[
  q\leq(1+2n)\,12n^2D_n^nNa_2^{1/n},
  \qquad
  q^n\leq[12n^2(1+2n)D_n^n]^n\,\mathfrak h_n(D_n,\alpha_n)\,4n\delta\,\frac b2 .
\]
This proves the first estimate.  The second follows from
$\JBM=\vol M^{1/n}\delta$ and \Cref{lem:max-simplex}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:BM}\textup{(a)} and of the first part of \textup{(c)}]
If $\dim(K+L)<n$ then $\vol M=\vol K=\vol L=0$ and $\JBM=0$; if $L=K+z$ then
$\JBM=0$.  Conversely, if $\JBM(K,L)=0$ and $\dim M=n$, then $q=0$ by
\Cref{prop:key-estimate}, and $L$ is a translate of $K$, the infimum in the
definition of $d$ being attained by compactness.  The estimates in (c) are
\Cref{prop:key-estimate}.
\end{proof}

\subsection{Distance to the equality set}

\begin{lemma}
\label{lem:BM-distance}
For $(K,L)\in\Kn\times\Kn$, with $E$ the distance to $\ZBM$,
\[
  \tfrac12\min\{q,s\}\leq E\leq10n\min\{q,s\}.
\]
If $K$ and $L$ are polytopes, the upper bound holds with comparators that are
pairs of polytopes.
\end{lemma}

\begin{proof}
If $(K'',L'')$ satisfies $L''=K''+z$, then
$\max\{d(K,K''),d(L,L'')\}\geq q/2$ by the triangle inequality; and
$\dH(K,\frac12(K+L+z))\leq\frac12\dH(K,L+z)$ for every $z$, so the pair
$(M,M)$, which lies in $\Kn\times\Kn$, is at distance at most $q/2$.  If
$\dim(K''+L'')<n$, there is a unit $u$ with $w_{K''}(u)=w_{L''}(u)=0$, and if
$K,L$ are within $\eta$ of $K'',L''$ then by \Cref{lem:widths}(b)
$s\leq w_M(u)=\frac12(w_K(u)+w_L(u))\leq2\eta$.  This proves the lower bound.
For the upper bound it remains to show $E\leq10ns$.  If $s>1/(8n)$ then
$E\leq q/2\leq\frac12\leq4ns$.  Otherwise let $u$ be a unit vector with
$w_M(u)=s$; then $w_K(u),w_L(u)\leq2s$.  By \Cref{lem:normalization}(b), the
normalized projections of $K$ and $L$ onto $u^\perp$ are within
$(\sqrt n+\frac12)2s\leq10ns$ of $K$ and $L$ (they have positive $W$, since
$2\sqrt n\,s<1$), and they lie in a common hyperplane direction, so their
sum has dimension less than $n$.  Midpoints and projections of polytopes are
polytopes.
\end{proof}

\subsection{Proof of the estimates in \texorpdfstring{\Cref{thm:BM}(b)}{Theorem 1.2(b)}}

Let $(K_0,L_0)\in\ZBM$, $M_0=\frac12(K_0+L_0)$, $m=\dim M_0\geq1$, $r=n-m$, and
$\mu=\frac12w_m(M_0)>0$.  Since $h_M=\frac12(h_K+h_L)$,
$d(M,M_0)\leq d\bigl((K,L),(K_0,L_0)\bigr)$, so by \Cref{lem:widths}(b)
$w_i(M)\geq\mu$ for $i\leq m$ whenever $d((K,L),(K_0,L_0))\leq\mu/2$.  In such a
neighbourhood, if $\dim M<n$ then $E=0$; otherwise
\Cref{prop:key-estimate} and \Cref{lem:BM-distance} apply, with $q,s\geq E/(10n)$ and
$b\leq1$.

\emph{$K_0$ and $L_0$ not translates.}  Then $r\geq1$, since otherwise
$\dim(K_0+L_0)=n$ and \Cref{thm:BM}(a) would make them translates; and
$m\geq2$, since if $m=1$ they are segments in parallel lines with equal $W$,
hence of equal length, hence translates.  Put $q_0=d(K_0,L_0)>0$; shrinking the
neighbourhood, $q\geq q_0/2$.  Then
\[
  \JBM\geq c_n\Bigl(\frac{q_0}2\Bigr)^n\bigl(\mu^ms^r\bigr)^{1/n}
  \geq c_n\Bigl(\frac{q_0}2\Bigr)^n\mu^{m/n}(10n)^{-r/n}E^{r/n}.
\]

\emph{Translates, $m\geq2$.}
$\JBM\geq c_nq^n(\mu^ms^r)^{1/n}\geq c_n\mu^{m/n}(10n)^{-n-r/n}E^{n+r/n}$.

\emph{Translates, $m=1$.}  Here $w_1(M)\geq\mu$, $w_2(M)=b$ and $w_i(M)\geq s$
for $i\geq3$, so $\prod_iw_i(M)\geq\mu bs^{r-1}$ and
\[
  \JBM\geq c_n\,\mu^{1/n}q^nb^{1/n-1}s^{(r-1)/n}
  \geq c_n\mu^{1/n}(10n)^{-n-(r-1)/n}E^{n+(r-1)/n},
\]
using $b\leq1$.

In each case the estimate $E\leq CJ^\theta$ holds near $(K_0,L_0)$ with
$\theta$ equal to the value in the table.  \qed

\subsection{Sharpness}
\label{subsec:BM-sharpness}

\begin{lemma}[Nested pairs]
\label{lem:nested}
Let $K\supseteq L$ be compact convex sets in $\R^n$ with $\vol L>0$, and let
$\lambda,\lambda'>0$.  Then
\[
  \frac{\JBM(\lambda K,\lambda'L)}{\vol{\tfrac12(\lambda K+\lambda'L)}^{1/n}}
  \leq\Bigl(\frac{\vol K}{\vol L}\Bigr)^{1/n}-1
  \leq\frac{\vol K-\vol L}{n\vol L}.
\]
\end{lemma}

\begin{proof}
Since $L\subseteq K$, $\frac12(\lambda K+\lambda'L)\subseteq\frac{\lambda+\lambda'}2K$, so
$\JBM(\lambda K,\lambda'L)\leq\frac{\lambda'}2(\vol K^{1/n}-\vol L^{1/n})$.  By the
Brunn--Minkowski inequality,
$\vol{\frac12(\lambda K+\lambda'L)}^{1/n}\geq\frac{\lambda+\lambda'}2\vol L^{1/n}$.
Divide, and use $(1+x)^{1/n}\leq1+x/n$.
\end{proof}

\paragraph{Pairs that are not translates.}
Let $K_0,L_0$ be as in the first line of the table, and for small $t>0$ let
$K_t=(K_0+t[-1,1]^n)/(1+2nt)$ and $L_t=(L_0+t[-1,1]^n)/(1+2nt)$, which lie in
$\Kn$.  Their midpoint is $M_t=(M_0+t[-1,1]^n)/(1+2nt)$.  It has minimum width
$s\geq2t/(1+2nt)\geq t$; its widths $w_i(M_t)$ for $i>m$ are at most $2\sqrt nt$
by \Cref{lem:widths}(b), and all its widths are at most $1$.  By
\Cref{lem:widths}(d), $\JBM(K_t,L_t)\leq\vol{M_t}^{1/n}\leq(2\sqrt nt)^{r/n}$.
By \Cref{lem:normalization}(a), $d(K_t,K_0),d(L_t,L_0)\leq(1+2n)\sqrt nt$, so
$(K_t,L_t)\to(K_0,L_0)$ and $q\geq q_0/2$ for small $t$; by
\Cref{lem:BM-distance}, $E(K_t,L_t)\geq t/2$.  Hence no estimate
$E\leq C\JBM^\theta$ with $\theta>n/r$ holds near $(K_0,L_0)$.

\paragraph{Translates, $m\geq2$.}
Let $K_0=L_0$ have dimension $m\geq2$, and fix a neighbourhood $\mathcal N$ of
$(K_0,K_0)$.  Translate so that the affine hull of $K_0$ is a linear subspace $U$,
and let $f_1,\dots,f_r$ be an orthonormal basis of $U^\perp$.  Choose an
$m$-dimensional polytope $P\subset U$ with $0$ in its relative interior such
that $(P/W(P),P/W(P))\in\mathcal N$, together with a ball around it.  Choose a unit
$u\in U$ that exposes a single vertex $v_0$ of $P$, and put
\[
  \widehat P=\conv\bigl(P\cup\{\pm f_1,\dots,\pm f_r\}\bigr),\qquad
  h=h_{\widehat P}(u)=\langle u,v_0\rangle>0,\qquad
  \widehat P_t=\widehat P\cap\{\langle u,\cdot\rangle\leq h-t\}.
\]
Let $g_0>0$ be the difference between $h$ and the largest value of
$\langle u,\cdot\rangle$ at the other generators of $\widehat P$ (the other
vertices of $P$ and the points $\pm f_i$, where it vanishes).  For
$0<t<\min\{g_0,h/2\}$:
\begin{enumerate}[label=(\roman*)]
\item Each $x\in\widehat P\setminus\widehat P_t$ is $(1-\sigma)v_0+\sigma y$ with $y$
in the convex hull of the other generators and $\sigma<t/g_0$.  Hence
$\widehat P\setminus\widehat P_t\subseteq v_0+(t/g_0)(\widehat P-v_0)$, so
$\vol{\widehat P}-\vol{\widehat P_t}\leq(t/g_0)^n\vol{\widehat P}$; and the point
$(1-t/g_0)v_0+(t/g_0)y\in\widehat P_t$ shows
$\dH(\widehat P,\widehat P_t)\leq(t/g_0)\diam\widehat P$.
\item $w_{\widehat P_t}(u)=w_{\widehat P}(u)-t$, because the minimum of
$\langle u,\cdot\rangle$ on $\widehat P$ is attained at a generator other than
$v_0$.  Let $u'\in U$ be a unit vector with $\langle u',v_0\rangle=0$, which
exists because $m\geq2$.  The maximum and minimum of $\langle u',\cdot\rangle$
on $\widehat P$ are nonzero, because $0\in\relint P$, and are attained at
generators other than $v_0$, which lie in $\widehat P_t$; so
$w_{\widehat P_t}(u')=w_{\widehat P}(u')>0$.
\item $\widehat P$ contains a ball $\rho_1B_n$, so $\widehat P_t$ contains
$\rho_2B_n$ with $\rho_2=\min\{\rho_1,h/2\}$.
\end{enumerate}
Let $\Phi_t$ be the linear map that is the identity on $U$ and multiplication by
$t$ on $U^\perp$, and let $K_t=\Phi_t\widehat P/W(\Phi_t\widehat P)$ and
$L_t=\Phi_t\widehat P_t/W(\Phi_t\widehat P_t)$.  As $t\to0$, $\Phi_t\widehat P\to P$
and, by (i), $\Phi_t\widehat P_t\to P$, so $(K_t,L_t)\to(P/W(P),P/W(P))$ and
the normalizing factors stay between two positive constants.  Constants below
depend on $P$, $u$ and $n$ but not on $t$.

\emph{The deficit.}  By \Cref{lem:nested} and (i), the ratio
$\JBM(K_t,L_t)/\vol{M_t}^{1/n}$ is at most $Ct^n$.  The widths of $\Phi_t\widehat P$
in directions of $U^\perp$ are at most $t\diam\widehat P$, so
$w_i(M_t)\leq Ct$ for $i>m$, and $\vol{M_t}^{1/n}\leq Ct^{r/n}$ by
\Cref{lem:widths}(d).  Hence $\JBM(K_t,L_t)\leq Ct^{n+r/n}$.

\emph{The distance.}  By (iii), $M_t$ contains a translate of $c\,\Phi_t B_n$, so
$s\geq ct$.  The widths in directions of $U$ are not changed by $\Phi_t$.  Let
$\lambda,\lambda'$ be the two normalizing factors, $a=w_{\widehat P}(u)$ and
$a'=w_{\widehat P}(u')$.  By (ii) the widths of $K_t$ and $L_t$ differ by
$\abs{\lambda a-\lambda'(a-t)}$ in the direction $u$ and by $\abs{\lambda-\lambda'}a'$ in the
direction $u'$.  If $\abs{\lambda-\lambda'}\geq\lambda't/(2a)$ the second difference is
at least $\lambda'ta'/(2a)$; otherwise the first is at least
$\lambda't-\abs{\lambda-\lambda'}a\geq\lambda't/2$.  By \Cref{lem:widths}(b),
$q\geq ct$, and by \Cref{lem:BM-distance}, $E(K_t,L_t)\geq ct$.

Hence an estimate $E\leq C'\JBM^\theta$ with $\theta>n/(n^2+r)$ fails on the
pairs $(K_t,L_t)$ for small $t$, which lie in $\mathcal N$.  As $\mathcal N$ was
arbitrary, the local exponent at $(K_0,K_0)$ is at most $n/(n^2+r)$.

\paragraph{Translates, $m=1$.}  Every neighbourhood of $(K_0,K_0)$, where $K_0$
is a segment, contains pairs $(K_1,K_1)$ with $K_1\in\Kn$ two-dimensional, at
which the local exponent is $n/(n^2+(n-2))=n/(n^2+r-1)$ by the previous case.
By \Cref{lem:exponent-basics}(a) the local exponent at $(K_0,K_0)$ is at most
$n/(n^2+r-1)$.

Together with the estimates of the previous subsection this proves
\Cref{thm:BM}(b) for $\Kn$.  \qed

\paragraph{Polytopes.}  Let the admissible pairs and the comparators be pairs
of polytopes in $\Kn$, and let $E_{\mathrm{pol}}\geq E$ be the corresponding
distance.  By \Cref{lem:BM-distance}, $E_{\mathrm{pol}}\leq10n\min\{q,s\}$, so
the estimates of the previous subsection hold for $E_{\mathrm{pol}}$ at every
polytope equality pair.  For sharpness, the pairs used above are pairs of
polytopes when $K_0,L_0$ are polytopes (in the case $m\geq2$ they are always
polytopes, and in the case $m=1$ one takes $K_1$ a polygon), and
$E_{\mathrm{pol}}\geq E$.  This proves the last sentence of \Cref{thm:BM}(b).

\subsection{The factor \texorpdfstring{$b$}{b}}

\begin{proposition}
\label{prop:b-necessary}
Let $n\geq2$, $0<t\leq\frac14$ and $t\leq s_n\leq\cdots\leq s_3\leq b\leq1$ (for
$n=2$ only $t\leq b\leq1$).  Let
\[
  P_b=\conv\{\pm e_1,\ (1-b)e_1+e_2,\ -e_2,\ \pm e_3,\dots,\pm e_n\},\qquad
  Q_b=P_b\cap\{x_1\leq1-t/2\},
\]
$\Lambda=\operatorname{diag}(1,b,s_3,\dots,s_n)$, $K=\Lambda P_b/W(\Lambda P_b)$ and
$L=\Lambda Q_b/W(\Lambda Q_b)$.  Then, with constants depending only on $n$,
\[
  E(K,L)\asymp t,\qquad
  \delta\asymp\frac{t^n}{b},\qquad
  \JBM(K,L)\asymp\Bigl(b\prod_{j\geq3}s_j\Bigr)^{1/n}\frac{t^n}{b},
  \qquad q^n\asymp b\,\delta .
\]
In particular, an estimate $q^n\leq C\varphi(b)\delta$ for all pairs with $\dim M=n$
is impossible for any function $\varphi$ with $\varphi(b)/b\to0$ as $b\to0$.
\end{proposition}

\begin{proof}
(i) Since $-(1-b)e_1\in P_b$, the midpoint $\frac12e_2$ of it and $(1-b)e_1+e_2$
lies in $P_b$, so $P_b\supseteq\frac12\conv\{\pm e_1,\dots,\pm e_n\}\supseteq
(2\sqrt n)^{-1}B_n$; the latter set lies in $\{x_1\leq\frac12\}\subseteq
\{x_1\leq1-t/2\}$, so $Q_b$ contains it too.  Also $P_b\subseteq[-1,1]^n$.

(ii) The only vertex of $P_b$ with $x_1>1-t/2$ is $e_1$, because
$1-b\leq1-t$.  So $P_b\cap\{x_1\geq1-t/2\}$ is the convex hull of $e_1$ and
$F=P_b\cap\{x_1=1-t/2\}$.  Writing a point of the removed set
$P_b\setminus Q_b$ as a convex combination $\sum_v\lambda_vv$ of the vertices,
$1-x_1=b\lambda_{(1-b)e_1+e_2}+2\lambda_{-e_1}+\sum_{v\in\{-e_2,\pm e_j\}}\lambda_v<t/2$,
so $-t/2<x_2<t/(2b)$ and $\abs{x_j}<t/2$ for $j\geq3$, and the removed set has
volume at most $\frac t2\cdot\frac tb\cdot t^{n-2}=t^n/(2b)$.  The point
$y_0=(1-\frac t2)e_1-\frac t2e_2$ lies on $[e_1,-e_2]$ and in $F$; for a removed
point $x=(1-\sigma)e_1+\sigma y$ with $y\in F$, the point $(1-\sigma)y_0+\sigma y\in F$
is within $\abs{e_1-y_0}=t/\sqrt2$ of $x$.  So $\dH(P_b,Q_b)\leq t/\sqrt2$.

(iii) Widths: $w_{P_b}(e_1)=2$, $w_{Q_b}(e_1)=2-t/2$, and $P_b,Q_b$ both have
width $2$ in the directions $e_2,\dots,e_n$, the vertex $(1-b)e_1+e_2$ lying in
$Q_b$.  Hence $W(\Lambda P_b)=2+2b+2\sum_{j\geq3}s_j\in[2,2n]$ and
$W(\Lambda Q_b)=W(\Lambda P_b)-t/2$.  In the direction $\xi=(e_1+2e_2)/\sqrt5$, the
widths of $\Lambda P_b$ and $\Lambda Q_b$ are both the width of $P_b$ in the
direction $(e_1+2be_2)/\sqrt5$; the linear function $x_1+2bx_2$ takes its maximum
$1+b$ on $P_b$ at $(1-b)e_1+e_2$ and its minimum $\min\{-1,-2b\}$ at $-e_1$ or
$-e_2$, all in $Q_b$.  So this common width $\omega$ is at least $2/\sqrt5$.

(iv) The distance.  By (iii),
$\abs{w_K(\xi)-w_L(\xi)}=\omega\abs{W(\Lambda P_b)^{-1}-W(\Lambda Q_b)^{-1}}\geq
\frac2{\sqrt5}\cdot\frac{t/2}{4n^2}$, so $q\geq t/(8\sqrt5\,n^2)$.  By (ii),
$\norm\Lambda\leq1$, \Cref{lem:widths}(c) and (iii), $q\leq C_nt$.  By (i),
$K$ and $L$ contain translates of $(4n^{3/2})^{-1}\Lambda B_n$ and lie in
translates of $\sqrt n\,\Lambda B_n$, and so does $M$; by \Cref{lem:widths}(e)
the principal widths of $M$ are comparable to $1,b,s_3,\dots,s_n$, with
factors depending only on $n$.  In particular $s\geq c_ns_n\geq c_nt$ (for
$n=2$, $s\geq c_2b\geq c_2t$), and \Cref{lem:BM-distance} gives $E\asymp t$.

(v) The deficit.  By \Cref{prop:key-estimate}, $\delta\geq q^n/(C_nb)\geq c_nt^n/b$.
By \Cref{lem:nested}, (i) and (ii), $\delta\leq(t^n/(2b))/(n\vol{Q_b})\leq C_nt^n/b$.
By \Cref{lem:widths}(d) and (iv), $\vol M^{1/n}\asymp(b\prod_js_j)^{1/n}$, and
$\JBM=\vol M^{1/n}\delta$.  With $q\asymp t$ this gives $q^n\asymp b\delta$.  If
$q^n\leq C\varphi(b)\delta$ held for all pairs, these examples, with $t=\min\{b,\frac14\}$ and $s_3=\dots=s_n=t$, would give
$b\leq C'\varphi(b)$ for all $b\in(0,1]$, with $C'$ depending only on $n$ and $C$.
\end{proof}

\section{Rogers--Shephard}
\label{sec:RS}

Throughout this section $n\geq2$, $N=n+1$, and for $K\in\Kn$
\[
  \ERS(K)=d(K,\ZRS),\qquad \Delta_{\T}(K)=d(K,\T_n),\qquad s(K)=w_n(K).
\]
The deficit $\JRS$ is invariant under translations and satisfies
$\JRS(\phi K)=\abs{\det\phi}\,\JRS(K)$ for every invertible linear map $\phi$, and
$\JRS(\lambda K)=\lambda^n\JRS(K)$ for $\lambda>0$.

\subsection{The equality set}

\begin{lemma}
\label{lem:RS-equality}
$\F_n$ and $\T_n$ are closed in $\Kn$; the members of $\T_n$ of dimension $n$
are exactly the simplices in $\Kn$, and $\T_n$ is the closure of the set of
these simplices.  For $K\in\Kn$, $\JRS(K)=0$ if and only if $K\in\ZRS$, and
\[
  \ERS(K)=\min\{d(K,\F_n),\Delta_{\T}(K)\}=\min\{d(K,\F_n),\,d(K,\T_n\setminus\F_n)\}.
\]
\end{lemma}

\begin{proof}
$K\in\F_n$ if and only if $w_n(K)=0$, a closed condition by
\Cref{lem:widths}(b).  If $K_j=\conv\{x^j_0,\dots,x^j_n\}\in\T_n$ converge to
$K$, translate so that $x^j_0=0$; the points have norm at most $1$ by
\Cref{lem:widths}(c), a subsequence of the lists converges, and $K$ is the
convex hull of the limit list.  An $n$-dimensional convex hull of at most
$n+1$ points has $n+1$ affinely independent generators and is a simplex.  A
member of $\T_n$ is the convex hull of a list of $n+1$ points, possibly with
repetitions; perturbing the list to an affinely independent one and
normalizing $W$ gives simplices in $\Kn$ converging to it.  If $\dim K<n$ then
$\vol K=\vol{K-K}=0$; if $\dim K=n$, the Rogers--Shephard inequality
$\vol{K-K}\leq\binom{2n}{n}\vol K$ holds with equality exactly for simplices
\cite{RogersShephard} (see also
\cite[p.~4 and Theorem~1.4 with $m=p=1$]{BrandenbergGonzalezMerinoGrundbacher}).  The last identity holds because
$\T_n\cap\F_n\subseteq\F_n$.
\end{proof}

\subsection{Sign sectors and a single protrusion}

Let $H=\{x\in\R^N:\sum_ix_i=1\}$, $H_0=\{z\in\R^N:\sum_iz_i=0\}$ and
$S=\{x\in H:x_i\geq0\}$, an $n$-simplex.  Volumes in $H$ and $H_0$ are taken by
dropping a fixed coordinate; all ratios below are independent of this choice.
For $I\subseteq[N]$ let $S_I=\{x\in S:x_i=0\text{ for }i\notin I\}$, the face on
$I$.

\begin{lemma}[Sign sectors]
\label{lem:sign-sectors}
For a nonempty proper subset $I\subset[N]$ with $\abs I=k$, the map
$(t,u,v)\mapsto t(u-v)$ from $[0,\infty)\times S_I\times S_{[N]\setminus I}$ to
$H_0$ is injective on $(0,\infty)\times\relint S_I\times\relint S_{[N]\setminus I}$, and
the images of these sets, over all such $I$, are disjoint and cover $H_0$ up to a
null set.  The point $t(u-v)$ lies in $S-S$ if and only if $t\leq1$.  Under
this map, Lebesgue measure on $H_0$ is
\[
  \binom{n-1}{k-1}\vol S\cdot nt^{n-1}dt\otimes\sigma_I\otimes\sigma_{[N]\setminus I},
\]
where $\sigma_J$ is the uniform probability on $S_J$.  In particular
$\sum_I\binom{n-1}{\abs I-1}=\binom{2n}{n}$, and $\vol{S-S}=\binom{2n}{n}\vol S$.
\end{lemma}

\begin{proof}
A point $z\in H_0$ with no zero coordinate determines $I=\{i:z_i>0\}$,
$t=\sum_{i\in I}z_i$, $u=z_I/t$ and $v=-z_{[N]\setminus I}/t$.  If $z=a-b$ with
$a,b\in S$ then $t\leq\sum_{i\in I}a_i\leq1$; conversely, if $t\leq1$ then
$z=a-b$ with $a=tu+(1-t)c$, $b=tv+(1-t)c$ for any $c\in S$.  Drop a coordinate
$j_0\notin I$; this does not change the measure on $H_0$,
since the normal $(1,\dots,1)$ of $H_0$ has equal components.  The $k$ coordinates $z_I=tu$ have Jacobian $t^{k-1}$ with respect
to $dt$ and $k-1$ coordinates of $u$, and the remaining $n-k$ free coordinates
$-tv$ have Jacobian $t^{n-k}$ with respect to $n-k$ coordinates of $v$.  With the
volumes $1/(k-1)!$, $1/(n-k)!$ and $1/n!$ of the corresponding coordinate
simplices, the measure of the sector $\{t\leq1\}$ is
$\frac1n\cdot\frac{1}{(k-1)!(n-k)!}=\binom{n-1}{k-1}\frac1{n!}$.  The sum is
Vandermonde's identity
$\sum_k\binom{n+1}k\binom{n-1}{n-k}=\binom{2n}n$.
\end{proof}

\begin{lemma}[A single protrusion]
\label{lem:protrusion}
Let $c\in[N]$ and $A_+\subseteq[N]\setminus\{c\}$ with $\abs{A_+}=h\geq2$, let
$0<t<1$, and let $p\in H$ have $p_c=-t$, $t\leq p_i\leq1$ for $i\in A_+$, and
$p_i=0$ otherwise.  Put $P=\conv(S\cup\{p\})$.  Then
\[
  \vol P=(1+t)\vol S,
  \qquad
  \JRS(P)=\Bigl(\binom{2n}{n}-2\binom{2n-h}{n-h}\Bigr)t\vol S .
\]
For $h=2$ the coefficient is $\binom{2n}{n}-2\binom{2n-2}{n-2}=\frac{n}{2n-1}\binom{2n}{n}$.
\end{lemma}

\begin{proof}
The point $p$ lies beyond the facet $\{x_c=0\}$ of $S$ only, so $P$ is $S$ with
a pyramid of height $t$ (measured in the coordinate $x_c$, in which $S$ has
height $1$) over that facet attached, and $\vol P=(1+t)\vol S$.

We claim $P-P=(P-S)\cup(S-P)$.  For $x=(1-\alpha)p+\alpha\sigma$ and
$y=(1-\beta)p+\beta\sigma'$ with $\sigma,\sigma'\in S$ and $\alpha\leq\beta$, and any $q\in S$,
\[
  x-y=\bigl((\beta-\alpha)p+\alpha\sigma+(1-\beta)q\bigr)-\bigl(\beta\sigma'+(1-\beta)q\bigr)\in P-S,
\]
and symmetrically $x-y\in S-P$ if $\alpha>\beta$.  The other inclusion is clear.
A point of $(P-S)\setminus(S-S)$ is $x-y$ with $x\in P\setminus S$ and $y\in S$, so
its $c$-coordinate is negative, while points of $(S-P)\setminus(S-S)$ have
positive $c$-coordinate.  These two increments are therefore disjoint, and they
have equal volume since $S-P=-(P-S)$.  Hence
$\JRS(P)=\binom{2n}{n}(1+t)\vol S-\binom{2n}{n}\vol S-2\bigl(\vol{P-S}-\vol{S-S}\bigr)$.

A point $z$ lies in $P-S$ if and only if $z\leq x$ coordinatewise for some
$x\in\lambda p+(1-\lambda)S$ and some $\lambda\in[0,1]$ (then $x-z\in S$, as the coordinate
sums agree).  Write $z=T(u-v)$ in the sector of a set $I$ as in
\Cref{lem:sign-sectors}, with $T>1$.  Such an $x$ exists if and only if
$\sum_i(z_i-\lambda p_i)_+\leq1-\lambda$.  Since $\sum_{i\in I}z_i=T$, this forces
$T-1\leq\lambda(\sum_{i\in I}p_i-1)$, which is impossible unless
$\sum_{i\in I}p_i>1$; as $\sum_{i\in A_+}p_i=1+t$ and each $p_i\geq t$ there, this
happens only if $A_+\subseteq I$ and $c\notin I$.  For such $I$ the condition
reads
\[
  T-1\leq\lambda t-\sum_{i\in A_+}(\lambda p_i-Tu_i)_+-(\lambda t-Tv_c)_+
\]
for some $\lambda\in[0,1]$.  The right side increases with slope $t$ until a
penalty becomes positive and is nonincreasing afterwards, since $p_i\geq t$.
So the condition is equivalent to
\[
  T\leq1+t,\qquad u_i\geq\frac{p_i(T-1)}{tT}\ (i\in A_+),\qquad v_c\geq\frac{T-1}{T}.
\]
For $u$ uniform on $S_I$ and $v$ uniform on $S_{[N]\setminus I}$, independent, these
events have probability
$\bigl(1-\frac{(1+t)(T-1)}{tT}\bigr)^{k-1}\bigl(1-\frac{T-1}{T}\bigr)^{n-k}$, with
$k=\abs I$, and multiplying by $nT^{n-1}$ gives $n\bigl((1+t-T)/t\bigr)^{k-1}$.
Integrating over $1\leq T\leq1+t$ and using \Cref{lem:sign-sectors}, the sector of
$I$ contributes $\binom{n-1}{k-1}\frac{nt}k\vol S=t\binom nk\vol S$ to
$\vol{P-S}-\vol{S-S}$.  There are $\binom{n-h}{k-h}$ admissible $I$ of size $k$,
and by Vandermonde's identity
$\sum_{k=h}^n\binom{n-h}{k-h}\binom nk=\binom{2n-h}{n-h}$.  This gives the
formula for $\JRS(P)$.  For $h=2$,
$\binom{2n-2}{n-2}=\frac{n-1}{2(2n-1)}\binom{2n}{n}$.
\end{proof}

\subsection{The estimates}

We use B\"or\"oczky's theorem~\cite[Theorem~1]{Boroczky}: if $K\subset\R^n$ is a
convex body and $\vol{K-K}=(1-\eps)\binom{2n}{n}\vol K$, then
\[
  1+\frac\eps n\leq d_{\mathrm{BM}}(K,\Delta)\leq1+n^{50n^2}\eps,
\]
where $d_{\mathrm{BM}}(K,\Delta)$ is the Banach--Mazur distance from $K$ to a simplex,
the least $\lambda\geq1$ such that $S\subseteq K\subseteq x+\lambda S$ for some
simplex $S$ and point $x$.
Put
\[
  L_n=\sqrt n+\tfrac12,\qquad G_n=1+2n,\qquad b_n=\frac{\binom{2n}{n}}{G_n\,n^{50n^2}} .
\]

\begin{proposition}
\label{prop:RS-estimates}
For every $K\in\Kn$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\min\{\Delta_{\T}(K),s(K)/2\}\leq\ERS(K)\leq\min\{\Delta_{\T}(K),L_ns(K)\}$;
\item $\JRS(K)\geq b_n\vol K\,\Delta_{\T}(K)$;
\item $\JRS(K)\geq\dfrac{b_n}{n!\,n\,L_n^{n-1}}\,\ERS(K)^n$.
\end{enumerate}
Let $K_0\in\ZRS$, $m=\dim K_0$, $r=n-m$ and $\mu=w_m(K_0)/2$.
\begin{enumerate}[label=\textup{(\alph*)},resume]
\item If $K_0\in\T_n$ and $d(K,K_0)\leq\mu/2$, then
$\JRS(K)\geq\dfrac{b_n\mu^m}{n!\,L_n^{r}}\,\ERS(K)^{r+1}$.
\item If $K_0\notin\T_n$, $\delta_0=\Delta_{\T}(K_0)$ and
$d(K,K_0)\leq\frac12\min\{\mu,\delta_0\}$, then
$\JRS(K)\geq\dfrac{b_n\mu^m\delta_0}{2\,n!\,L_n^{r}}\,\ERS(K)^{r}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \Cref{lem:RS-equality} it suffices to show
$s/2\leq d(K,\F_n)\leq L_ns$.  The lower bound holds because $w_n$ vanishes on
$\F_n$ and is $2$-Lipschitz (\Cref{lem:widths}(b)).  If $s=0$ then $K\in\F_n$.
Otherwise $\dim K=n$; let $u$ be a unit vector with $w_K(u)=s$.  The projection
$K'$ of $K$ onto $u^\perp$ has dimension $n-1\geq1$, so $W(K')>0$, and
$K'/W(K')\in\F_n$ is within $L_ns$ of $K$ by \Cref{lem:normalization}(b).

(b) If $\dim K<n$ there is nothing to prove.  Otherwise put
$\eps=1-\vol{K-K}/(\binom{2n}{n}\vol K)$, so $\JRS(K)=\binom{2n}{n}\vol K\,\eps$,
and $\lambda=d_{\mathrm{BM}}(K,\Delta)\leq1+n^{50n^2}\eps$.  By compactness there are a
simplex $S$ and a point $x$ with $S\subseteq K\subseteq x+\lambda S$; if $\lambda>1$
write $x+\lambda S=c+\lambda(S-c)$.  From $S\subseteq c+\lambda(S-c)$ we get
$\langle u,c\rangle\leq h_S(u)$ for every $u$, so $c\in S$, and then
\[
  h_{c+\lambda(S-c)}(u)-h_S(u)=(\lambda-1)\bigl(h_S(u)-\langle u,c\rangle\bigr)
  \leq(\lambda-1)w_S(u).
\]
Hence $\dH(K,S)\leq(\lambda-1)\diam K\leq\lambda-1$, and by
\Cref{lem:normalization}(a) $\Delta_{\T}(K)\leq d(K,S/W(S))\leq G_n(\lambda-1)\leq
G_nn^{50n^2}\eps$.
The argument uses the estimate only for small $\eps$: if
$d_{\mathrm{BM}}(K,\Delta)\leq1+C\eps$ holds for $\eps\leq\eps_n$, the same argument gives
$\JRS(K)\geq\frac{\binom{2n}{n}}{G_nC}\vol K\,\Delta_{\T}(K)$ there, while for
$\eps>\eps_n$ we have $\Delta_{\T}(K)\leq1<\eps/\eps_n$, since any two members of
$\Kn$ that contain the origin are within Hausdorff distance $1$ by
\Cref{lem:widths}(c), and so $\JRS(K)=\binom{2n}{n}\vol K\,\eps
\geq\binom{2n}{n}\eps_n\vol K\,\Delta_{\T}(K)$; so (b) holds with $b_n$ replaced by
the smaller of the two constants $\binom{2n}{n}/(G_nC)$ and $\binom{2n}{n}\eps_n$.

The same linear order, with another constant, also follows from
\cite[Theorem~1.5, first claim, with $m=p=1$ and $q=\infty$]{BrandenbergGonzalezMerinoGrundbacher}.
There $D^1_1K=K-K$ and $C_{n,1,\infty}=\binom{2n}{n}$, and the distance used,
$\inf\{\rho:u+K\subseteq T\subseteq v+\rho K\}$ over simplices $T$ and points
$u,v$, is $d_{\mathrm{BM}}(K,\Delta)$: put $S=(T-v)/\rho$, and conversely take
$T=x+\lambda S$.  After a translation that puts the origin in $K$, that theorem
gives, with $\gamma_n=\binom{2n}{n}/n$ and for $0\leq\eps<1/\gamma_n$,
\[
  d_{\mathrm{BM}}(K,\Delta)\leq1+\gamma_n\eps+\frac{\gamma_n^2\eps^2}{2(1-\gamma_n\eps)},
\]
hence $d_{\mathrm{BM}}(K,\Delta)\leq1+\frac32\gamma_n\eps$ for
$\eps\leq1/(2\gamma_n)$.  The argument above then gives
$\Delta_{\T}(K)\leq\frac32G_n\gamma_n\eps$, that is,
$\JRS(K)\geq\frac{2n}{3G_n}\vol K\,\Delta_{\T}(K)$ for $\eps\leq1/(2\gamma_n)$, and the
preceding paragraph, with $C=\frac32\gamma_n$ and
$\eps_n=1/(2\gamma_n)$, gives (b) with $b_n$
replaced by $\min\{2n/(3G_n),\binom{2n}{n}\eps_n\}=2n/(3G_n)$.
Since $\binom{2n}{n}\leq4^n\leq\frac{2n}3\,n^{50n^2}$, we have $2n/(3G_n)\geq b_n$
for $n\geq2$, so this route also gives (b) as stated.  For $n\geq4$ the
proof of that theorem uses the inequality
$V(-K[k],K[n-k])\leq\binom nk\vol K$ between mixed volumes, for
$2\leq k\leq n-2$, of Kotrbat\'y and Mouamine~\cite{KotrbatyMouamine}.

(c) By \Cref{lem:widths}(c),(d), $\vol K\geq w_1(K)s^{n-1}/n!\geq s^{n-1}/(n\,n!)$.
By (a), $\Delta_{\T}\geq\ERS$ and $s\geq\ERS/L_n$; insert these in (b).

(d) If $d(K,K_0)\leq\mu/2$ then $w_j(K)\geq w_m(K_0)-\mu=\mu$ for $j\leq m$, so
$\vol K\geq\mu^ms^r/n!$ by \Cref{lem:widths}(d).  Insert this in (b) and use (a).

(e) As in (d), and in addition
$\Delta_{\T}(K)\geq\delta_0-d(K,K_0)\geq\delta_0/2$.
\end{proof}

\subsection{Sharpness}

\paragraph{Case I: $K_0\notin\T_n$.}
Then $m\geq2$, since segments lie in $\T_n$.  For $0<t\leq1/(2n)$ let
$K_t=(K_0+t[-1,1]^n)/(1+2nt)\in\Kn$.  It contains a cube of side $2t/(1+2nt)\geq t$,
so $s(K_t)\geq t$; and $d(K_t,K_0)\leq G_n\sqrt nt$ by
\Cref{lem:normalization}(a).  For $t\leq\delta_0/(2G_n\sqrt n)$ this gives
$\Delta_{\T}(K_t)\geq\delta_0/2\geq t/2$ once also $t\leq\delta_0$, and so
$\ERS(K_t)\geq t/2$ by \Cref{prop:RS-estimates}(a).  The principal widths
$w_j(K_0+t[-1,1]^n)$ with $j>m$ are at most $2\dH(K_0+t[-1,1]^n,K_0)\leq2\sqrt nt$
by \Cref{lem:widths}(b), so those of $K_t$ are too, and all principal widths of
$K_t$ are at most $1$; by \Cref{lem:widths}(d),
\[
  \JRS(K_t)\leq\binom{2n}{n}\vol{K_t}\leq\binom{2n}{n}(2\sqrt n)^rt^r .
\]
Hence no estimate $\ERS\leq C\JRS^\theta$ with $\theta>1/r$ holds near $K_0$.

\paragraph{Case II: $K_0\in\T_n$.}
This case includes the simplices ($r=0$).  Translate so that the affine hull of
$P=K_0$ is a linear subspace $U$ of dimension $m\geq1$, and let $f_1,\dots,f_r$
be an orthonormal basis of $U^\perp$.  Choose a list $p_0,\dots,p_n$ with
$P=\conv\{p_0,\dots,p_n\}$, repetitions allowed, three distinct indices $A,B,C$
and a unit vector $u\in U$ with
\[
  \langle u,p_A\rangle=\langle u,p_B\rangle=h_P(u)\eqqcolon H_u,
  \qquad g\defeq H_u-\langle u,p_C\rangle>0 .
\]
For $m\geq2$ take an edge $[p_A,p_B]$ of $P$, a vector $u$ exposing exactly this
edge and a vertex $p_C$ not on it.  For $m=1$, $P$ is a segment
$[p_C,p_A]$; take a list in which $p_A$ occurs twice, as $p_A=p_B$, and
$u=(p_A-p_C)/\abs{p_A-p_C}$.

Choose $m+1$ indices whose points are affinely independent and lift these
points to $v_i=p_i$; lift the other $r$ points to $v_i=p_i+f_{k(i)}$ with
distinct $k(i)$.  The points $v_0,\dots,v_n$ are affinely independent; let $S^*$ be
their simplex, $L_*\geq1$ the larger of $1$ and the largest norm of the gradients
of the barycentric coordinates $\beta_0,\dots,\beta_n$ of $S^*$, and
\[
  w=v_*+t(v_*-v_C),\quad v_*=\tfrac12(v_A+v_B),\qquad
  Q_t=\conv(S^*\cup\{w\}).
\]
The barycentric coordinates of $w$ are $\frac{1+t}2$ at $A$ and $B$, $-t$ at $C$,
and $0$ elsewhere.  Let $\Phi_t$ be the identity on $U$ and multiplication by
$t$ on $U^\perp$, $P_t=\Phi_tQ_t$ and $\widehat P_t=P_t/W(P_t)$.

Let $0<t\leq\min\{\frac1{10},\frac1{12n}\}$.  The points $\Phi_tv_i$ are within $t$ of $p_i$.  Also $\Phi_tv_*$ is within
$t/\sqrt2$ of $\frac12(p_A+p_B)\in P$, and
$\abs{\Phi_tv_*-\Phi_tv_C}\leq\diam P+t/\sqrt2+t\leq1+2t$, so
$\Phi_tw=\Phi_tv_*+t(\Phi_tv_*-\Phi_tv_C)$ is within $t/\sqrt2+t(1+2t)<2t$ of
$\frac12(p_A+p_B)$.  Hence
$\dH(P_t,P)\leq2t$; since $W(P)=1$, $\frac12\leq W(P_t)\leq2$ and
$d(\widehat P_t,P)\leq3G_nt$ by \Cref{lem:normalization}(a).  By
\Cref{lem:protrusion} with $h=2$, and since $\det\Phi_t=t^r$,
\begin{equation}
  \JRS(\widehat P_t)=\frac{n}{2n-1}\binom{2n}{n}\frac{\vol{S^*}}{W(P_t)^n}\,t^{r+1}.
  \label{eq:RS-exact}
\end{equation}

We show $\ERS(\widehat P_t)\geq\frac12\min\{1/(NL_*),c_*\}\,t$, where
$c_*=\min\{1/(100L_*),g/100\}$.  By \Cref{lem:RS-equality}, it suffices to bound
the distance to $\F_n$ and the distance to the simplices.

\emph{Distance to $\F_n$.}  At the barycentre of $S^*$ every $\beta_i$ equals
$1/N$, so $S^*$ contains the ball of radius $1/(NL_*)$ about it.  Hence $P_t$
contains the image of this ball under $\Phi_t$, $s(P_t)\geq2t/(NL_*)$,
$s(\widehat P_t)\geq t/(NL_*)$, and $d(\widehat P_t,\F_n)\geq t/(2NL_*)$ by
\Cref{prop:RS-estimates}(a).  Every member of $\T_n$ of dimension less than $n$
lies in $\F_n$, so it remains to consider $n$-dimensional simplices.

\emph{Distance to simplices.}  Suppose an $n$-dimensional simplex $Y$, of any size
and position, satisfies $\dH(P_t,Y)<c_*t$.  Then $Y^*=\Phi_t^{-1}Y$ satisfies
$\dH(Q_t,Y^*)<c_*$, because $\norm{\Phi_t^{-1}}\leq1/t$.

Since $v_i\in Q_t$, some point of $Y^*$ is within $c_*$ of $v_i$, so
$\beta_i\geq1-L_*c_*$ there, and hence at some vertex $y_i$ of $Y^*$.  On $Q_t$,
$\beta_i+\beta_j\leq1+t$ for $i\neq j$ (it is at most $1$ on $S^*$ and at most
$1+t$ at $w$), so on $Y^*$, $\beta_i+\beta_j\leq1+t+2L_*c_*$.  If $y_i=y_j$ we
would get $2-2L_*c_*\leq1+t+2L_*c_*$, impossible since $4L_*c_*\leq\frac1{25}<1-t$.
So $y_0,\dots,y_n$ are distinct, and they are all the vertices of $Y^*$.

The point $\Phi_tw\in P_t$ has $\langle u,\Phi_tw\rangle=\langle u,w\rangle=H_u+tg$,
because $u\in U$.  So some vertex $y$ of $Y$ has $\langle u,y\rangle\geq
H_u+tg-c_*t$, and some $x\in P_t$ with $\abs{x-y}<c_*t$ has
$\langle u,x\rangle\geq H_u+tg-2c_*t$.  Write $\Phi_t^{-1}x=(1-\kappa)\varsigma+\kappa w$
with $\varsigma\in S^*$ and $\kappa\in[0,1]$.  Since $\langle u,\varsigma\rangle\leq H_u$,
$\kappa tg\geq tg-2c_*t$, that is $\kappa\geq1-2c_*/g$.  As every $\beta_i(w)\leq\frac{1+t}2$,
\[
  \beta_i(\Phi_t^{-1}x)\leq(1-\kappa)+\kappa\,\frac{1+t}2\leq\frac{1+t}2+\frac{2c_*}g
  \qquad\text{for every }i,
\]
and since $\abs{\Phi_t^{-1}y-\Phi_t^{-1}x}<c_*$, every $\beta_i(\Phi_t^{-1}y)$ is at most
$\frac{1+t}2+\frac{2c_*}g+L_*c_*<1-L_*c_*$.  But $\Phi_t^{-1}y$ is one of the vertices
$y_i$, which has $\beta_i(y_i)\geq1-L_*c_*$.  This contradiction shows that no
simplex is within $c_*t$ of $P_t$, and since $W(P_t)\leq2$, no normalized simplex
is within $c_*t/2$ of $\widehat P_t$.

Together with \eqref{eq:RS-exact}, and since $\widehat P_t\to K_0$, no estimate
$\ERS\leq C\JRS^\theta$ with $\theta>1/(r+1)$ holds near $K_0$.

\subsection{Proof of \texorpdfstring{\Cref{thm:RS}}{Theorem 1.4}}

The zero set of $\JRS$ is $\ZRS$ by \Cref{lem:RS-equality}.  If $K_0$ is a
simplex, \Cref{prop:RS-estimates}(d) with $r=0$ gives $\ERS\leq C\JRS$ near
$K_0$, and Case II shows that no larger exponent works.  If $K_0\in\T_n$ has
dimension $n-r$ with $1\leq r\leq n-1$, \Cref{prop:RS-estimates}(d) and Case II
give the exponent $1/(r+1)$; if $K_0\notin\T_n$, \Cref{prop:RS-estimates}(e) and
Case I give $1/r$.  In each case the estimate holds with the exponent itself.
Finally, at a segment ($r=n-1$, a member of $\T_n$) the local exponent is $1/n$,
so the exponent $1/n$ in \Cref{prop:RS-estimates}(c) cannot be improved.  \qed

\section{Loomis--Whitney in \texorpdfstring{$\R^3$}{R3}}
\label{sec:LW}

For a compact convex set $K\subset\R^3$ put
\[
  a_i=w_K(e_i),\qquad A_{ij}=\vol{\pi_{ij}K},\qquad V=\vol K,\qquad
  B(K)=\prod_{i=1}^3\Bigl[\min_{x\in K}x_i,\max_{x\in K}x_i\Bigr],
\]
$\mathsf B=\vol{B(K)}=a_1a_2a_3$ and $C=A_{12}A_{13}A_{23}$, so that
$\JLW(K)=C-V^2$.  We write
\[
  q=\dH\bigl(K,B(K)\bigr),\qquad s=\min_{i<j}w_2(\pi_{ij}K),
\]
where $w_2(\pi_{ij}K)$ is the minimum width of the planar set $\pi_{ij}K$ in the
plane of $x_i,x_j$.  Since $K\subseteq\pi_{ij}K\times[\min x_k,\max x_k]$ for
$\{i,j,k\}=\{1,2,3\}$, we have $V\leq a_kA_{ij}$; in particular $V=0$ when some
$A_{ij}=0$.

\subsection{Equality configurations}

\begin{lemma}
\label{lem:LW-classification}
A set $K\in\Kt$ belongs to $\ZLW$ if and only if it is of one of the six types
listed in \Cref{thm:LW}, with the listed dimensions of $\pi_{12}K,\pi_{13}K,\pi_{23}K$.
\end{lemma}

\begin{proof}
The boxes in $\Kt$ have three, two or one positive side lengths: these are the
first, second and fifth types.  A three-dimensional set has three
two-dimensional projections, so a non-box member of $\ZLW$ has dimension at
most two.  If $\dim K=2$ and $U$ is the plane parallel to $K$, then $\pi_{ij}$
restricted to $U$ has rank one exactly when its kernel $\R e_k$ lies in $U$.  If
$U$ contains no coordinate axis, all three projections are two-dimensional and
$K\notin\ZLW$; if it contains exactly one, the ranks are $1,2,2$, and $K$ is not
a box because a two-dimensional box lies in a coordinate plane; if it contains
two, $U$ is a coordinate plane, the ranks are $1,1,2$, and $K$ is either a
rectangle with sides parallel to the axes or of the third type.  If $\dim K=1$,
$K$ is a segment; it is parallel to an axis (ranks $0,1,1$) or not (ranks
$1,1,1$).  Points are not in $\Kt$.
\end{proof}

\subsection{Comparison with the enclosing box}

The following lemma is a quantitative form of the Loomis--Whitney inequality
for convex sets.  Its proof follows the entropy method of Ellis, Friedgut,
Kindler and Yehudayoff~\cite{EFKY}, with an additional step that compares the
product of the marginal laws with the uniform law on the enclosing box.

\begin{lemma}
\label{lem:LW-product}
Let $K\subset\R^3$ be a convex body and $x=1-V/\mathsf B$.  Then
\[
  \lambda\,x\leq1-\frac{V^2}{C}\leq2x,
  \qquad
  \lambda=\frac12\Bigl(\frac4{27e^2}\Bigr)^3>\frac1{250000}.
\]
In particular $C\geq V^2$, with equality if and only if $K=B(K)$.
\end{lemma}

\begin{proof}
Let $X=(X_1,X_2,X_3)$ be uniform on $K$, write $h$ for differential entropy and
$\mathsf I$ for mutual information, and write $X_{ij}=(X_i,X_j)$.  All the
entropies are finite.  We use the standard facts that $h(X)=\log V$ (direct computation), that
$h(Y)\leq\log\vol{\mathrm{supp}\,Y}$ for a random vector $Y$ with a density $f$
(by Jensen's inequality, $h(Y)=\mathbb E\log(1/f(Y))\leq\log\mathbb E[1/f(Y)]
=\log\vol{\{f>0\}}\leq\log\vol{\mathrm{supp}\,Y}$), and the chain rule with nonnegativity of conditional
mutual information (both follow from the definitions by Fubini's theorem, and
the latter is the nonnegativity of relative entropy).  Put
\[
  \Gamma=h(X_{12})+h(X_{13})+h(X_{23})-2h(X)\leq\log\frac C{V^2}.
\]
For $\{i,j,k\}=\{1,2,3\}$,
$\Gamma=\bigl[h(X_{ik})+h(X_{jk})-h(X_k)-h(X)\bigr]+\bigl[h(X_{ij})+h(X_k)-h(X)\bigr]
=\mathsf I(X_i;X_j\mid X_k)+\mathsf I(X_{ij};X_k)\geq\mathsf I(X_{ij};X_k)$.  Hence the
total correlation satisfies
\[
  \sum_{i=1}^3h(X_i)-h(X)=\mathsf I(X_1;X_2)+\mathsf I(X_{12};X_3)
  \leq\mathsf I(X_{13};X_2)+\mathsf I(X_{12};X_3)\leq2\Gamma .
\]
Let $\mu_i$ be the law of $X_i$ and $\nu=\mu_1\otimes\mu_2\otimes\mu_3$, a
probability measure on $B(K)$.  The total correlation is the relative entropy
of the law of $X$ with respect to $\nu$, which is at least $-\log\nu(K)$, as one
sees by comparing with $\nu$ restricted to $K$ and normalized.  Hence
$\nu(K)\geq e^{-2\Gamma}\geq(V^2/C)^2$, that is,
\begin{equation}
  \frac{V^2}{C}\leq\nu(K)^{1/2}.
  \label{eq:LW-entropy}
\end{equation}

Assume $x>0$.  Let $\sigma_i$ be the uniform probability on the interval
$I_i=[\min x_i,\max x_i]$ of length $a_i$, and $f_i=d\mu_i/d\sigma_i$.  For
$\{i,j,k\}=\{1,2,3\}$ the function $u_i=(1-x)f_i$ is the area of the section of
$K$ at the value $\xi$ of $x_i$ divided by $a_ja_k$; so $0\leq u_i\leq1$,
$\int u_i\,d\sigma_i=1-x$, and $u_i^{1/2}$ is concave on $I_i$ by the
Brunn--Minkowski inequality in the plane.  The interval
$T_i=\{u_i\geq(1-x)/3\}$ is nonempty, and since $1-u_i\geq\frac23$ off $T_i$,
$\sigma_i(I_i\setminus T_i)\leq\frac32x$.  For $0\leq\tau\leq1$, concavity gives
$f_i\geq\tau^2/3$ on $(1-\tau)I_i+\tau T_i$, an interval whose complement has
$\sigma_i$-measure at most $\tau\sigma_i(I_i\setminus T_i)\leq\frac32\tau x$.

Let $\sigma_H$ be the uniform probability on $B(K)\setminus K$, which has volume
$x\mathsf B$.  A set of the form $\{y:y_i\in E_i\}$ has $\sigma_H$-measure at most
$\sigma_i(E_i)/x$.  Taking $\tau=\sqrt3\,e^{-\varsigma/2}$ when $\varsigma\geq\log3$, we
get, with $A_*=\frac{3\sqrt3}2$,
\[
  \sigma_H\bigl(-\log f_i>\varsigma\bigr)\leq\min\{1,A_*e^{-\varsigma/2}\}
  \quad(\varsigma\geq0),
  \qquad
  \int(-\log f_i)_+\,d\sigma_H\leq2(1+\log A_*).
\]
The density of $\nu$ with respect to the uniform probability on $B(K)$ is
$f_1f_2f_3$, so by Jensen's inequality
\[
  \nu\bigl(B(K)\setminus K\bigr)=x\int f_1f_2f_3\,d\sigma_H
  \geq x\exp\Bigl(-\sum_i\int(-\log f_i)_+\,d\sigma_H\Bigr)\geq x\,(eA_*)^{-6}.
\]
With \eqref{eq:LW-entropy} and $1-\sqrt{1-y}\geq y/2$,
$1-V^2/C\geq\frac12(1-\nu(K))\geq\frac12(eA_*)^{-6}x=\lambda x$, and
$(eA_*)^2=27e^2/4<50$ gives $\lambda>\frac12\cdot50^{-3}$.  If $x=0$ the lower bound
is \eqref{eq:LW-entropy}.

For the upper bound, $A_{ij}\leq a_ia_j$, so $C\leq\mathsf B^2$ and
$1-V^2/C\leq1-(1-x)^2\leq2x$.  Finally $x=0$ if and only if $K=B(K)$, since $K$
is closed and convex.
\end{proof}

\subsection{Global estimates}

\begin{proposition}
\label{prop:LW-global}
For every $K\in\Kt$,
\[
\begin{gathered}
  \min\Bigl\{\frac q{1+\sqrt3},\frac s2\Bigr\}\leq\ELW(K)\leq\min\{q,2s\},\\
  \JLW(K)\geq\frac{\mathsf B}{24\,000\,000}\,\ELW(K)^3,
  \qquad
  \ELW(K)\leq50\,\JLW(K)^{1/5}.
\end{gathered}
\]
\end{proposition}

\begin{proof}
Write $E=\ELW(K)$.  Since $W(B(K))=W(K)=1$ and $B(K)\in\ZLW$, $E\leq q$.  Let
$u$ be a unit vector in the plane of $x_i,x_j$ with $w_{\pi_{ij}K}(u)=s$; then
$w_K(u)=s$.  The projection $K'$ of $K$ onto $u^\perp$ is not a point: otherwise $\pi_{ij}K$
would be a segment parallel to $u$, and $w_{\pi_{ij}K}(u)$ would be its length
rather than its minimum width.  So $W(K')>0$, and $\pi_{ij}K'$ lies in a line,
so $K'/W(K')\in\ZLW$, and
\Cref{lem:normalization}(b) with $j=2$ gives $E\leq(\sqrt2+\frac12)s\leq2s$.

Conversely, let $Z\in\ZLW$ with $d(K,Z)<\eta$.  If $Z$ is a box and
$\dH(K,Z+z)<\eta$, the coordinate intervals of $K$ and of the box $Z+z$ are within
$\eta$ of each other, so $\dH(B(K),Z+z)\leq\sqrt3\eta$ and $q<(1+\sqrt3)\eta$.  If
$\vol{\pi_{ij}Z}=0$, then $w_2(\pi_{ij}Z)=0$, and since orthogonal projection does
not increase Hausdorff distance, $s\leq2\eta$ by \Cref{lem:widths}(b).  This
proves the first pair of inequalities.

For the second, assume $C>0$; otherwise $K\in\ZLW$ and $E=0$.  Then every
$a_i>0$ and $\mathsf B>0$.  Put $x=1-V/\mathsf B$.  By \Cref{lem:LW-product} if
$V>0$, and trivially if $V=0$ (then $x=1$),
\begin{equation}
  \JLW\geq\lambda xC,\qquad C\geq V^2,\qquad \lambda>\frac1{250000}.
  \label{eq:LW-lambda}
\end{equation}
Since $s\leq\min_ia_i$ and $E\leq2s$, every $a_i\geq E/2$.  Let $z\in B(K)$ be at
distance $q$ from $K$.  In each coordinate interval of $B(K)$ choose a subinterval
of length $E/2$ containing the corresponding coordinate of $z$.  Their product
contains $z$, has diameter $\sqrt3E/2<q$, and therefore misses $K$; hence
\begin{equation}
  x\mathsf B=\vol{B(K)\setminus K}\geq E^3/8 .
  \label{eq:LW-corner}
\end{equation}
Each planar projection has area at least half its diameter times its minimum
width (\Cref{lem:widths}(d) in the plane).  Ordering $a_1\geq a_2\geq a_3$,
$C\geq\frac18s^3a_1^2a_2\geq\frac18s^3\mathsf B$.  If $x\leq\frac23$, then
$C\geq V^2=(1-x)^2\mathsf B^2\geq\mathsf B^2/9$, and \eqref{eq:LW-lambda},
\eqref{eq:LW-corner} give $\JLW\geq\lambda\mathsf BE^3/72$.  If $x\geq\frac23$, then
$\JLW\geq\frac23\lambda\cdot\frac18s^3\mathsf B\geq\lambda\mathsf BE^3/96$.  In both cases
$\JLW\geq\mathsf BE^3/(96\cdot250000)=\mathsf BE^3/24\,000\,000$.

For the third, $a_1\geq\frac13$ and $a_2,a_3\geq E/2$, so $\mathsf B\geq E^2/12$ and
$\JLW\geq E^5/288\,000\,000$; as $50^5=312\,500\,000$, $E\leq50\JLW^{1/5}$.
\end{proof}

\subsection{Box equality configurations}

\begin{proposition}
\label{prop:LW-boxes}
Let $K_0\in\Kt$ be a box with $m\geq1$ positive side lengths, $r=3-m$,
$A_0$ the product and $a^0_*$ the least of its positive side lengths.  If
$d(K,K_0)\leq a^0_*/4$, then
\[
  \JLW(K)\geq\frac{A_0}{192\,000\,000}\,\ELW(K)^{3+r}.
\]
The local exponent of $\JLW$ at $K_0$ is $1/(3+r)$, and it is attained.
\end{proposition}

\begin{proof}
By \Cref{lem:widths}(b), each side length of $K$ in a direction where $K_0$ has
positive length is at least half of that length, and the others are at least
$E/2$ by the proof of \Cref{prop:LW-global}.  So $\mathsf B\geq A_0E^r/8$, and the
estimate follows from \Cref{prop:LW-global}.

For sharpness, place $K_0$ with a vertex at the origin, let $P_t$ be the box
obtained by giving each of the $r$ vanishing sides the length $2t$, and let
$K_t=P_t\cap\{x_1+x_2+x_3\geq t\}$ for $0<t<a^0_*/2$.  Every pair projection of
$K_t$ equals that of $P_t$, because the remaining coordinate can be chosen at
least $t$; so $B(K_t)=P_t$, and with $\mathsf B_t=2^rA_0t^r$,
\[
  \vol{K_t}=\mathsf B_t-\frac{t^3}6,\qquad
  \JLW(K_t)=\mathsf B_t^2-\Bigl(\mathsf B_t-\frac{t^3}6\Bigr)^2
  =\frac{2^rA_0}3t^{3+r}-\frac{t^6}{36}.
\]
$W(K_t)=1+2rt$, and $\JLW$ is homogeneous of degree $6$, so
$\JLW(K_t/(1+2rt))\leq Ct^{3+r}$.  The distance from $P_t$ to $K_t$ is attained at a
vertex of $P_t$; every vertex other than the origin lies in $K_t$, and the
origin is at distance $t/\sqrt3$ from $K_t$, so $q(K_t)=t/\sqrt3$.  The pair
projections of $K_t$ are rectangles with sides at least $2t$, so $s(K_t)\geq2t$.
By \Cref{prop:LW-global},
$\ELW(K_t/(1+2rt))\geq t/(\sqrt3(1+\sqrt3)(1+2rt))$.  Since $K_t/(1+2rt)\to K_0$,
no estimate with an exponent larger than $1/(3+r)$ holds near $K_0$.
\end{proof}

\subsection{Non-box equality configurations}

\begin{proposition}
\label{prop:LW-nonboxes}
Let $K_0\in\ZLW$ not be a box, let $D_0$ be the number of its pair projections
of dimension one, and let $m_{ij}=\dim\pi_{ij}K_0$.  Then every $m_{ij}\geq1$,
$D_0\in\{1,2,3\}$ is $1$, $2$, $3$ for the fourth, third and sixth types of
\Cref{thm:LW} respectively, and the local exponent of $\JLW$ at $K_0$ is
$1/D_0$, attained.  Precisely, with
\[
  U_0=\prod_{m_{ij}=2}A^0_{ij}\prod_{m_{ij}=1}\diam(\pi_{ij}K_0),
  \qquad
  \delta_0=\max_{a^0_ia^0_j>0}\Bigl(1-\frac{A^0_{ij}}{a^0_ia^0_j}\Bigr)>0,
\]
and $\rho_0$ the least of $1$, $\delta_0a^0_{i_*}a^0_{j_*}/40$ for a pair $(i_*,j_*)$
attaining $\delta_0$, $\diam(\pi_{ij}K_0)/4$ for $m_{ij}=1$, and $A^0_{ij}/12$ for
$m_{ij}=2$, every $K\in\Kt$ with $d(K,K_0)\leq\rho_0$ satisfies
\[
  \JLW(K)\geq\frac{\delta_0U_0}{250000\cdot2^{4+2D_0}}\,\ELW(K)^{D_0}.
\]
\end{proposition}

\begin{proof}
A pair projection of dimension zero would make $K_0$ a segment parallel to an
axis, which is a box; so every $m_{ij}\geq1$, and $D_0$ counts the projections
of dimension one.  The values of $D_0$ for the three types are the lists of dimensions in
\Cref{lem:LW-classification}.  For a set in a plane containing exactly one axis,
or for a segment not parallel to an axis, some pair projection is a segment
while both of its coordinate widths are positive, so $\delta_0=1$.  For a
two-dimensional set in a coordinate plane that is not a rectangle with sides
parallel to the axes, its projection to that plane is a proper closed convex
subset of its bounding rectangle, so $\delta_0>0$.

Let $d(K,K_0)\leq\eta\leq\rho_0$ and $E=\ELW(K)$, and assume $C>0$.  Diameters of
projections change by at most $2\eta$, so the positive ones at least halve.  For
planar sets $Y,Y'$ with $\dH(Y,Y')\leq\eta\leq1$ and coordinate widths summing to
at most $1$, $\vol Y\leq\vol{Y'+[-\eta,\eta]^2}\leq\vol{Y'}+2\eta+4\eta^2$, so the
pair projection areas change by at most $6\eta$ and the positive ones at least
halve.  Products $a_ia_j$ change by at most $4\eta$.  For the pair
$(i_*,j_*)$, using $V\leq a_kA_{i_*j_*}$,
\[
  x=1-\frac V{\mathsf B}\geq1-\frac{A_{i_*j_*}}{a_{i_*}a_{j_*}}
  \geq\frac{\delta_0a^0_{i_*}a^0_{j_*}-10\eta}{a^0_{i_*}a^0_{j_*}+4\eta}
  \geq\frac{\frac34\delta_0}{1+\frac1{10}}\geq\frac{\delta_0}2 .
\]
For each projection with $m_{ij}=1$, $A_{ij}\geq\frac12\diam(\pi_{ij}K)\,s\geq
\frac14\diam(\pi_{ij}K_0)\,s$; for the others $A_{ij}\geq\frac12A^0_{ij}$.  Hence
$C\geq2^{-3-D_0}U_0s^{D_0}$.  With \eqref{eq:LW-lambda} and $s\geq E/2$,
\[
  \JLW\geq\lambda\,\frac{\delta_0}2\,2^{-3-D_0}U_0\Bigl(\frac E2\Bigr)^{D_0}
  =\frac{\lambda\,\delta_0U_0}{2^{4+2D_0}}\,E^{D_0}.
\]

For sharpness let $K_t=(K_0+[0,t]^3)/(1+3t)\in\Kt$.  Adding one coordinate segment at a time, and using
$\vol{C+[0,t]e}=\vol C+t\,\vol{\mathrm{proj}_{e^\perp}C}$ for a unit vector $e$
(each line parallel to $e$ that meets $C$ meets $C+[0,t]e$ in a segment longer
by $t$; integrate over the lines),
\[
  \vol{\pi_{ij}(K_0+[0,t]^3)}=A^0_{ij}+t(a^0_i+a^0_j)+t^2,
  \qquad
  \vol{K_0+[0,t]^3}=t\sum_{i<j}A^0_{ij}+t^2+t^3,
\]
using $a^0_1+a^0_2+a^0_3=1$ and $V_0=0$.  The leading term of
$\JLW(K_0+[0,t]^3)$ is:
for one projection of dimension one, say $\pi_{12}$,
$t(a^0_1+a^0_2)A^0_{13}A^0_{23}$;
for a set in the plane of $x_1,x_2$ (so $a^0_3=0$),
$t^2A^0_{12}(a^0_1a^0_2-A^0_{12})$;
for a segment not parallel to an axis,
$t^3\prod_{i<j}(a^0_i+a^0_j)$.
These coefficients are positive, because every pair projection has positive
diameter and, in the second case, $K_0$ is not a rectangle with sides parallel
to the axes.  As $\JLW$ is homogeneous of degree $6$,
$\JLW(K_t)\leq Ct^{D_0}$.  Every pair projection of $K_t$ contains a square of
side $t/(1+3t)$, so $s(K_t)\geq t/(1+3t)$.  The map $Y\mapsto\dH(Y,B(Y))$ is
$(1+\sqrt3)$-Lipschitz for $\dH$ and invariant under translation, $q(K_0)>0$, and
$d(K_t,K_0)\leq\sqrt3(1+2\cdot3)t$ by \Cref{lem:normalization}(a); so
$q(K_t)\geq q(K_0)/2\geq(1+\sqrt3)t$ for small $t$, and
$\ELW(K_t)\geq t/(2(1+3t))$ by \Cref{prop:LW-global}.  Since $K_t\to K_0$, no
estimate with an exponent larger than $1/D_0$ holds near $K_0$.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:LW}}{Theorem 1.5}}

By \Cref{lem:LW-product}, $\JLW\geq0$ on $\Kt$, with equality for a
three-dimensional $K$ only if $K$ is a box; if $V=0$ then $\JLW=C$, which
vanishes exactly when some pair projection has zero area; and every box has
$C=\mathsf B^2=V^2$.  So the zero set of $\JLW$ is $\ZLW$.  The uniform estimate is
\Cref{prop:LW-global}.  By \Cref{lem:LW-classification}, every member of $\ZLW$
is a box with $3$, $2$ or $1$ positive sides, with local exponent $1/3$, $1/4$
or $1/5$ by \Cref{prop:LW-boxes}, or one of the other three types, with local
exponent $1$, $1/2$ or $1/3$ by \Cref{prop:LW-nonboxes}.  All are attained.  The
local exponent $1/5$ at a segment parallel to an axis shows that the uniform
exponent $1/5$ cannot be improved.  \qed

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}